\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,tabularx,graphicx}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathcal Q_u}
\newcommand{\E}{\mathfrak E_u}
\newcommand{\Zp}{\mathcal Z_+^\circ}
\newcommand{\Zm}{\mathcal Z_-^\circ}
\newcommand{\Qcirc}{\mathcal Q_u^\circ}
\newcommand{\Ind}{\mathbf 1}
\newcommand{\wt}{\widetilde\omega}
\newcommand{\Rset}{\mathsf R}
\newcommand{\ml}{\mathrm{ml}}

\title{Differential Spectra of the Functions $F_{2,u}(x)=x^2(1+u\chi(x))$ over Finite Fields}
\author{Guanghong Sun  \\
\begin{tabular}{cc}
    {\scriptsize   School of Mathematics, Hohai University, Nanjing
210098, China}\\
 {\scriptsize E-mail: sgh2006@163.com}
 \end{tabular}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $q=p^n\equiv3\pmod4$, let $\chi$ be the quadratic character of
$\mathbb F_q$ with $\chi(0)=0$, and consider
$F_{2,u}(x)=x^2(1+u\chi(x))$ for
$u\in\mathbb F_q^*\setminus\{\pm1\}$. We determine its complete
differential spectrum. Fixing the input difference at $1$, we split
the difference equation into two linear and two quadratic branches;
their root slots yield exact factorial-moment formulas for
$C_2,C_3,C_4,C_5$. These moments are expressed through explicit
finite-field character sums, including all
exceptional outputs and boundary corrections. We treat the special parameters $u=\pm1/3$ when $p>3$ separately,
prove $\Delta_{F_{2,u}}\le5$ (with $\Delta_{F_{2,u}}\le4$ at these
special parameters), and give a pointwise test for each possible
multiplicity.
Binomial inversion gives all six fixed-direction spectrum entries,
and scaling yields the spectrum for all nonzero input differences; the
zero input-difference row is added separately.
\end{abstract}


\section{Introduction}

Differential properties of finite-field maps are important in the design
and analysis of substitution functions used in symmetric cryptography.
Differential uniformity, introduced by Nyberg~\cite{Nyberg}, measures
the largest number of solutions of a prescribed difference equation.
For a map $F:\mathbb F_q\to\mathbb F_q$, it is defined by
\[
\Delta_F:=\max_{a\in\mathbb F_q^*,\,b\in\mathbb F_q}
\#\{x\in\mathbb F_q:F(x+a)-F(x)=b\}.
\]
The differential spectrum gives a finer description: under the standard
nonzero-difference convention, it records the number of pairs $(a,b)$,
with $a\ne0$, for which the difference equation has each possible
number of solutions. It therefore distinguishes functions that have
the same differential uniformity but different distributions of
differential multiplicities; see also~\cite{Carlet}. We also state
the trivial contribution from the zero input difference separately.

A useful family in this setting is the quadratic-character binomial
\[
F_{r,u}(x)=x^r(1+u\chi(x)),
\]
where $q$ is an odd prime power, $\chi$ is its quadratic character,
and $r$ and $u$ are parameters. The differential-spectrum problem has
been studied for several choices of the exponent. For $q\equiv3\pmod4$ with $q\ge7$ and
$r=q-2$, the map can be written as
\[
F_{q-2,u}(x)=x^{q-2}+u x^{(q-3)/2},
\]
with both sides taking the value $0$ at $x=0$. This is the generalized
Ness--Helleseth family, extending the ternary family introduced by
Ness and Helleseth~\cite{NessHelleseth}. Xia et
al.~\cite{XiaNessHelleseth,XiaGeneralNessHelleseth} obtained
differential-spectrum formulas in complementary settings: in
characteristic $3$ when $\chi(u+1)=\chi(u-1)$ or $u\in\mathbb F_3$,
and for the generalized case with $q\equiv3\pmod4$, $q\ge7$, and
$\chi(u+1)=\chi(u-1)$. The resulting formulas involve quadratic
character sums of cubic polynomials. For $q=3^n$ with odd $n$, Ren et al.~\cite{RenXiongYan} subsequently treated the remaining
ternary range $\chi(u+1)\ne\chi(u-1)$ and
$u\notin\mathbb F_3$, expressing the spectrum through two quadratic
character sums. Thus, the known spectrum results for this exponent
have been obtained by combining parameter-specific classifications.

Another related choice is the quarter-power exponent
$r=(q+1)/4$. Koo and Kwon~\cite{KooKwon} determined the differential
and boomerang spectra at $u=\pm1$ and established
differential-uniformity results for $u\ne\pm1$. These results further
illustrate that both the exponent and the parameter range are essential
in the study of the differential spectrum. More exponent $r$ see \cite{KooEtAl}.

The case $r=2$ is particularly relevant here. Budaghyan and
Pal~\cite{BudaghyanPal} considered the binomial
$x^{(q+3)/2}+v x^2$ in their study of arithmetization-oriented APN
permutations. For $v\ne0$, this binomial is exactly
$vF_{2,v^{-1}}(x)$, so it is the same family after reparametrization
and a nonzero output scaling. They exhibited small-field APN examples
computationally and proved the uniform upper bound
$\Delta_{F_{2,u}}\leq5$ for $u\in\mathbb F_q\setminus\{0,\pm1\}$. Mesnager and Wu~\cite{MesnagerWu}
then studied this same family over $q\equiv3\pmod4$: they determined
its differential uniformity for nonzero parameters and obtained the
differential spectra of the endpoint cases $u=\pm1$ (together with
related boomerang results). In particular, their work gives a detailed
classification of the maximum differential multiplicity, but it does
not give the complete six-entry differential spectrum for general
$u\in\mathbb F_q^*\setminus\{\pm1\}$. Ren and Yan~\cite{RenYan}
independently obtained character-sum expressions for the endpoint
spectra through the binomials $f_{\varepsilon}(x)=x^{(q+3)/2}+\varepsilon x^2$
with $\varepsilon=\pm1$. Indeed,
$f_{\varepsilon}=\varepsilon F_{2,\varepsilon}$, so these are the
same endpoint maps up to a nonzero output scaling. Thus the endpoint
cases and the differential
uniformity of the non-endpoint cases have been substantially studied,
whereas an exact description of the full multiplicity distribution
for general non-endpoint $u$ remains the problem addressed here.

Throughout this paper, let $q=p^n\equiv3\pmod4$, let $\chi$ be the
quadratic character of $\mathbb F_q$ extended by $\chi(0)=0$, and
assume
\[
u\in\mathbb F_q^*\setminus\{\pm1\}.
\]
We determine the complete differential spectrum of $F_{2,u}$ for all
such $q$ and $u$. More precisely, we give exact formulas for the six
fixed-direction spectrum entries and an explicit pointwise test for the number of
solutions of
\[
F_{2,u}(x+a)-F_{2,u}(x)=b.
\]
The formulas include the special values $u=\pm1/3$ when $p>3$.

We fix the input difference at $1$ and retain the two roots of each
quadratic branch as separate root slots. Counting subsets of the four
disjoint branch root sets gives exact identities for the factorial
moments $C_2,C_3,C_4,C_5$. The two quadratic discriminants are linked
by the conic $z^2+w^2=2(1-u^2)$. For generic parameters, we evaluate
the resulting sums by explicit quadratic-character expansions on this
conic and on two parameter lines, with all exceptional outputs and
boundary corrections included. When $\chi(1-u^2)=1$, the nonexceptional
fifth-moment contribution vanishes; when $\chi(1-u^2)=-1$, it is
expressed by a seven-factor expansion whose nonzero coefficients form
35 signed orbits. For $p>3$, the parameters $u=\pm1/3$ are treated directly from the
original branches. We also prove $\Delta_{F_{2,u}}\le5$ for every
allowed parameter and the sharper bound $\Delta_{F_{2,u}}\le4$ at
these special values. Equivalently, the pointwise counts satisfy
$N_u(b)\le5$ for every $b$, and $N_u(b)\le4$ at these special
parameters. These results give a pointwise multiplicity test and, by
binomial inversion, all six fixed-direction spectrum entries. The scaling
identity then gives the spectrum for every nonzero input difference.


The paper is organized as follows. Section~\ref{sec:setup} derives
the four-branch root-slot representation, proves the multiplicity
bound, and establishes the factorial-moment identities and their
conic lift. Section~\ref{sec:generic-sums} gives the generic
character-sum formulas and proves the coefficient and boundary
identities. Section~\ref{sec:special} treats $u=\pm1/3$ when $p>3$, and
Section~\ref{sec:inversion} combines the moment formulas into the
complete differential spectrum. Section~\ref{sec:conclusion} concludes the paper.
The appendices give the full second-moment boundary data, the
computational checks, and an optional point-count interpretation of
affine character sums.


\section{Difference equation and root-slot decomposition}\label{sec:setup}

Let $q=p^n\equiv3\pmod4$, where $p$ is odd, and let $\chi$ be the quadratic character of $\F_q$, extended by $\chi(0)=0$. Thus $\chi(-1)=-1$. Throughout the paper the parameter satisfies $u\in\F_q^*\setminus\{\pm1\}$. For $t\in\F_q$, define the zero-aware indicators
\[
I_+(t)=\begin{cases}1,&\chi(t)=1,\\0,&\chi(t)\ne1,\end{cases}
\qquad
I_-(t)=\begin{cases}1,&\chi(t)=-1,\\0,&\chi(t)\ne-1.\end{cases}
\]
In particular, $I_+(0)=I_-(0)=0$. Write
\[
F_{2,u}(x)=x^2(1+u\chi(x)).
\]
For $a,b\in\F_q$, define
\[
\delta_u(a,b)=\#\{x\in\F_q:F_{2,u}(x+a)-F_{2,u}(x)=b\}.
\]
For the fixed input difference $1$, put
\[
D_u(x)=F_{2,u}(x+1)-F_{2,u}(x),\qquad
N_u(b)=\#\{x\in\F_q:D_u(x)=b\}.
\]
For $j\ge0$, write
\[
\widetilde\omega_j(u):=\#\{b\in\F_q:N_u(b)=j\}.
\]
The all-direction counts are
\[
\omega_j^*(u):=\#\{(a,b)\in\F_q^*\times\F_q:\delta_u(a,b)=j\},
\qquad
\omega_j^{\mathrm{all}}(u):=\#\{(a,b)\in\F_q^2:\delta_u(a,b)=j\}.
\]
We use the factorial moments
\[
C_k(u)=\sum_{b\in\F_q}\binom{N_u(b)}{k},\qquad C_0=q.
\]
In particular, $C_1=q$ because $\sum_bN_u(b)=q$.

Throughout the main generic results we assume
\begin{equation}
 uAB\lambda_A\lambda_B\ne0,
 \qquad A=1+u,\quad B=1-u,
 \quad \lambda_A=A(1-3u),\quad \lambda_B=B(1+3u).
 \label{eq:generic}
\end{equation}
For the generic character-sum and boundary formulas, put
\[
c:=2AB=2(1-u^2),
\]
so that the norm conic is $z^2+w^2=c$. The generic character-sum formulas below use the nonvanishing condition in \eqref{eq:generic}. Within the allowed parameter range, its only failures are $u=\pm1/3$ when $p>3$; these two values are treated separately in \Cref{sec:special}. In characteristic $3$, the factors $1\pm3u$ equal $1$, so the generic condition is automatic.

\begin{proposition}\label{prop:scaling}
For every $a\in\F_q^*$,
\[
F_{2,u}(ax)=a^2F_{2,u\chi(a)}(x),
\]
and hence
\[
\delta_u(a,b)=N_{u\chi(a)}(b/a^2)
=\delta_u\left(1,\frac{\chi(a)b}{a^2}\right).
\]
Thus, for each fixed $a\in\F_q^*$, the map
$b\mapsto \chi(a)b/a^2$ is a bijection of $\F_q$, and the
multiplicity distribution in direction $a$ is exactly the
distribution in direction $1$. In particular, it suffices to
determine the differential spectrum for $a=1$.
Moreover,
\[
F_{2,-u}(x)=F_{2,u}(-x),\qquad
D_{-u}(x)=-D_u(-x-1),
\]
so the fixed-direction spectra for $u$ and $-u$ coincide:
\[
\wt_j(-u)=\wt_j(u).
\]
Consequently, the spectrum over all nonzero input differences is $(q-1)$ times the fixed-direction spectrum, with the output coordinate rescaled. If zero input differences are included, the row $a=0$ contributes $q-1$ additional zero entries and one entry equal to $q$.
\end{proposition}

\begin{proof}
For $a\ne0$, the identity $\chi(ax)=\chi(a)\chi(x)$ gives
$F_{2,u}(ax)=a^2F_{2,u\chi(a)}(x)$. In the difference equation,
the substitution of the original variable by $ay$ gives
$\delta_u(a,b)=N_{u\chi(a)}(b/a^2)$. Also,
$\chi(-x)=-\chi(x)$, so $F_{2,-u}(x)=F_{2,u}(-x)$.
Taking the difference at $x$ and $x+1$ yields
$D_{-u}(x)=-D_u(-x-1)$, and hence
$N_{-u}(t)=N_u(-t)$. Since $\chi(a)\in\{1,-1\}$, we obtain
\[
N_{u\chi(a)}(b/a^2)
=N_u\left(\chi(a)b/a^2\right),
\]
which proves the asserted identity. The map
$b\mapsto\chi(a)b/a^2$ is a bijection of $\F_q$, so every
nonzero input direction has the same multiplicity distribution as
the direction $a=1$. Finally, the row $a=0$ has one output count
$q$ and $q-1$ output counts equal to zero.
\end{proof}

In particular, the pointwise count $N_u(b)$ is not itself the
differential uniformity: it counts solutions for the single input
difference $1$ and a fixed output difference $b$. Moreover,
$D_{-u}(x)=-D_u(-x-1)$ gives $N_{-u}(b)=N_u(-b)$. Together with
the scaling identity for $\delta_u(a,b)$, this shows that every
nonzero input difference has the same maximal multiplicity. Thus
\[
\Delta_{F_{2,u}}
=\max_{a\in\F_q^*,\,b\in\F_q}\delta_u(a,b)
=\max_{b\in\F_q}N_u(b).
\]

\subsection{Four branches and the root-slot representation}\label{sec:rootslots}

Set
\[
I_\varepsilon(t)=\frac{1-\Ind_{t=0}+\varepsilon\chi(t)}2,
\qquad \varepsilon\in\{1,-1\}.
\]
Then $I_\varepsilon(t)$ is the indicator of $t\ne0$ and $\chi(t)=\varepsilon$.

\begin{proposition}\label{prop:fourbranches}
For $x\ne0,-1$, the value of $D_u(x)$ is
\begin{equation}
\begin{array}{c|c}
(\chi(x),\chi(x+1))&D_u(x)\\ \hline
(+1,+1)&A(2x+1)\\
(-1,-1)&B(2x+1)\\
(+1,-1)&-2ux^2+2Bx+B\\
(-1,+1)&2ux^2+2Ax+A.
\end{array}
\label{eq:branches}
\end{equation}
The endpoints are
\[
D_u(0)=A,\qquad D_u(-1)=-B.
\]
\end{proposition}

\begin{proof}
For $x\ne0,-1$, write $\epsilon=\chi(x)$ and
$\eta=\chi(x+1)$. Direct expansion gives
\[
D_u(x)=2x+1+u\bigl(\eta(x+1)^2-\epsilon x^2\bigr).
\]
If $(\epsilon,\eta)=(1,1)$, this is
$(1+u)((x+1)^2-x^2)=A(2x+1)$. If
$(\epsilon,\eta)=(-1,-1)$, it is
$(1-u)((x+1)^2-x^2)=B(2x+1)$. For the two mixed cases,
\begin{align*}
(\epsilon,\eta)=(1,-1):\quad
D_u(x)&=2x+1-u\bigl((x+1)^2+x^2\bigr)\\
&=-2ux^2+2(1-u)x+(1-u)
=-2ux^2+2Bx+B,\\
(\epsilon,\eta)=(-1,1):\quad
D_u(x)&=2x+1+u\bigl((x+1)^2+x^2\bigr)\\
&=2ux^2+2(1+u)x+(1+u)
=2ux^2+2Ax+A.
\end{align*}
Finally, $F_{2,u}(0)=0$ and
$F_{2,u}(-1)=1-u=B$, so
$D_u(0)=A$ and $D_u(-1)=-B$.
\end{proof}

We now encode the four branch equations by their candidate roots.
The character indicators below retain exactly those candidates that
belong to the corresponding sign branch.

The two linear branches have roots
\[
x_A(b)=\frac{b-A}{2A},\qquad x_B(b)=\frac{b-B}{2B}.
\]
Define
\[
\ell_A(b)=I_+(x_A(b))I_+(x_A(b)+1),\qquad
\ell_B(b)=I_-(x_B(b))I_-(x_B(b)+1),
\]
and
\[
L_1(b)=\ell_A(b)+\ell_B(b),\qquad L_2(b)=\ell_A(b)\ell_B(b).
\]
The two quadratic branches have discriminants
\[
z^2=AB-2ub,\qquad w^2=AB+2ub.
\]
For a root parameter $z$ or $w$, set
\[
p(z)=I_+\!\left(\frac{B+z}{2u}\right)
      I_-\!\left(\frac{A+z}{2u}\right),
\]
\[
m(w)=I_-\!\left(\frac{w-A}{2u}\right)
      I_+\!\left(\frac{w-B}{2u}\right).
\]
For a nonexceptional output, define
\[
P_1(b)=p(z)+p(-z),\quad P_2(b)=p(z)p(-z),
\]
\[
M_1(b)=m(w)+m(-w),\quad M_2(b)=m(w)m(-w),
\]
where the expressions are interpreted as zero when the corresponding discriminant has no square root.

The exceptional output set is
\begin{equation}
\E=\left\{A,-B,\frac{AB}{2u},-\frac{AB}{2u}\right\},
\label{eq:exceptional}
\end{equation}
with repeated values removed if a special parameter is considered. In the generic range its four elements are distinct. For any $b\in\F_q$, define the distinct root sets
\[
Z_u(b)=\{z\in\F_q:z^2=AB-2ub\},\qquad
W_u(b)=\{w\in\F_q:w^2=AB+2ub\}.
\]

\begin{lemma}\label{lem:rootcount}
For $b\notin\E$,
\[
N_u(b)=L_1(b)+P_1(b)+M_1(b).
\]
For $b\in\E$, the exact count is
\begin{equation}
\begin{aligned}
N_u(b)={}\Ind_{b=A}+\Ind_{b=-B}
+\ell_A(b)+\ell_B(b)
+\sum_{z\in Z_u(b)}p(z)+\sum_{w\in W_u(b)}m(w).
\end{aligned}
\label{eq:pointwise-exceptional}
\end{equation}
The root sets are sets, not multisets; in particular, a zero discriminant
contributes its single root once.
\end{lemma}

\begin{proof}
The two linear equations have the unique roots $x_A(b)$ and $x_B(b)$;
by the definitions of $I_+$ and $I_-$, their contributions are exactly
$\ell_A(b)$ and $\ell_B(b)$. For the first mixed branch, put
$z=2ux-B$. Substitution into
$-2ux^2+2Bx+B=b$ gives
\[
z^2=AB-2ub,\qquad x=\frac{B+z}{2u},\qquad
x+1=\frac{A+z}{2u}.
\]
Thus its valid roots are precisely the elements represented by
$p(z)$ and $p(-z)$. For the second mixed branch, put $w=2ux+A$;
then
\[
w^2=AB+2ub,\qquad x=\frac{w-A}{2u},\qquad
x+1=\frac{w-B}{2u},
\]
so its valid roots are represented by $m(w)$ and $m(-w)$.
The four character-sign cases are disjoint, and the indicator factors
exclude $x=0,-1$ from the mixed branches. Hence, if
$b\notin\E$, neither a branch endpoint nor a repeated quadratic root
occurs, and the four root slots give
$N_u(b)=L_1+P_1+M_1$.

The only output values at which the nonexceptional formula changes
are the endpoint values $A,-B$ and the two zero-discriminant values
$AB/(2u),-AB/(2u)$. For such a value, the endpoint terms are
$\Ind_{b=A}$ and $\Ind_{b=-B}$. The indicators $p(z)$ and $m(w)$ retain exactly the valid roots from the two mixed branches and vanish
at the excluded endpoints. Since $Z_u(b)$ and $W_u(b)$ are sets, a
zero discriminant contributes once. This gives
\eqref{eq:pointwise-exceptional} and completes the proof.
\end{proof}

\begin{theorem}\label{thm:maxmult}
For every $u\in\F_q^*\setminus\{\pm1\}$, $\Delta_{F_{2,u}}=\max_{b\in\F_q}N_u(b)\le5$.

If $p>3$ and $u=\pm1/3$, the stronger bound $\Delta_{F_{2,u}}=\max_{b\in\F_q}N_u(b)\le4 $
holds.
\end{theorem}

\begin{proof}
By the scaling identity above, it suffices to establish the pointwise
bounds for the fixed input difference $1$. For $b\notin\E$, each of
$L_1,P_1,M_1$ is at most two. Suppose first that $N_u(b)\ge6$ in the
generic range. Then all three slots are full:
\[
\ell_A=\ell_B=1,\qquad p(z)=p(-z)=m(w)=m(-w)=1.
\]
Put $\beta=\chi(uB)$ and $\gamma=\chi(2u)$. From the four positive
mixed-root indicators we obtain
\[
\chi(B-z)=\chi(B+z)=\gamma,
\quad \chi(A-z)=\chi(A+z)=-\gamma.
\]
From the two negative mixed-root indicators we obtain
\[
\chi(w-B)=\gamma,\qquad \chi(w+B)=-\gamma.
\]
Using $z^2=AB-2ub$ and $w^2=AB+2ub$, the linear $B$-branch candidates
can be rewritten as
\[
x_B(b)=\frac{B^2-z^2}{4uB}
      =\frac{(B-z)(B+z)}{4uB},\qquad
x_B(b)+1=\frac{w^2-B^2}{4uB}
      =\frac{(w-B)(w+B)}{4uB}.
\]
Since $\chi(4uB)=\beta$, it follows that
\[
\chi(x_B(b))=\frac{\gamma^2}{\beta}=\beta,
\qquad
\chi(x_B(b)+1)=\frac{-\gamma^2}{\beta}=-\beta.
\]
These two values are opposite, whereas $\ell_B=1$ requires both to
be $-1$. This contradiction proves $N_u(b)\le5$ for nonexceptional
outputs.

At the four generic exceptional outputs, substitute the output directly
into $z^2=AB-2ub$ and $w^2=AB+2ub$. In particular, at $b=-B$
the endpoint root is $w=B$ (not a $z$-root), so the corresponding
$w$-discriminant is $B^2$:
\[
\begin{array}{c|c|c|c}
b&z^2&w^2&\text{upper bound for }N_u(b)\\\hline
A&\lambda_A&A^2&1+1+2+1=5\\
-B&\lambda_B&B^2&1+1+2+1=5\\
AB/(2u)&0&2AB&2+1+2=5\\
-AB/(2u)&2AB&0&2+2+1=5
\end{array}
\]
At $b=A$, the root $w=A$ is $x=0$, so the endpoint contributes
once, $\ell_A=0$, and $M_1\le1$. The remaining linear slot has
size at most one and $P_1\le2$, giving the first bound. At $b=-B$,
$w=B$ is $x=-1$, so the endpoint contributes once, $\ell_B=0$,
and $M_1\le1$, giving the second bound. At the two zero-discriminant
outputs, respectively $P_1\le1$ and $M_1\le1$; all other slots have
size at most two. This proves the generic bound.

Now let $u=1/3$; the case $u=-1/3$ follows from
\Cref{prop:scaling}. Here $A=4/3$, $B=2/3$, and for a nonexceptional
output with $z^2=AB-2ub$ one has
\[
x_A(b)=\frac{b-A}{2A}=-\frac9{16}z^2.
\]
Since $z\ne0$ and $-1$ is a nonsquare, $\chi(x_A(b))=-1$.
Consequently $P_1>0$ forces $\ell_A=0$. If $P_1=M_1=2$, the
calculation above gives
$\chi(x_B)=\beta$ and $\chi(x_B+1)=-\beta$, so $\ell_B=0$.
There are now three cases. If $P_1=0$, then
$N_u(b)=L_1+M_1\le2+2=4$. If $P_1=1$, then $\ell_A=0$ and
$N_u(b)\le1+1+2=4$. If $P_1=2$, then $\ell_A=0$; when $M_1\le1$
we get $N_u(b)\le1+2+1=4$, while $M_1=2$ forces $\ell_B=0$
and gives $N_u(b)=2+2=4$.

For the special exceptional set $\{A,-B,-A\}$, direct substitution
again accounts for every root. At $b=A$, $z=0$ and $w=\pm A$;
one $w$-root is $x=0$, and $\ell_A=0$, so
$N_u(A)\le1+1+1+1=4$. At $b=-B$, $w=\pm B$ and one root is
$x=-1$, while $\ell_B=0$. If $\delta=\chi(3)=1$, then
$\chi(x_A(-B))=-1$, so $\ell_A=0$; if $\delta=-1$, then
$z^2=A$ is a nonsquare and $P_1=0$. In either case
$N_u(-B)\le4$. Finally, at $b=-A$ one has $w=0$ and $z=\pm A$. The root
$z=-A$ gives $x=-1$ and is excluded, while $z=A$ contributes at
most one root. Moreover, $w=0$ gives $x=-A/(2u)=-2$, so that
$x+1=-1$ and $m(0)=0$. Since
$x_A(-A)=(-A-A)/(2A)=-1$, we also have $\ell_A=0$; the other
linear branch contributes at most one root. There is no endpoint
contribution at $b=-A$. Hence
\[
N_u(-A)\le 1+1=2.
\]
The special bound follows.
\end{proof}

\subsection{Pointwise classification of the multiplicities}\label{sec:pointwise-multiplicity}

Theorem~\ref{thm:maxmult} shows that at most five roots occur for any
output. For a nonexceptional output, the six candidate root slots
therefore give a direct test for its exact multiplicity. This is the
pointwise form of the root-count formula in Lemma~\ref{lem:rootcount};
exceptional outputs are already covered by
\eqref{eq:pointwise-exceptional}.

For $b\notin\E$, define six zero-one quantities
\begin{equation}
\begin{aligned}
e_1(u,b)&=\ell_A(b),\qquad e_2(u,b)=\ell_B(b),\\
e_3(u,b)&=p(z),\qquad e_4(u,b)=p(-z),\\
e_5(u,b)&=m(w),\qquad e_6(u,b)=m(-w),
\end{aligned}
\label{eq:pointwise-six-slots}
\end{equation}
where $z^2=AB-2ub$ and $w^2=AB+2ub$. If either discriminant is
a nonsquare, its corresponding two entries are zero. Since $b\notin
\E$, every existing pair consists of two distinct roots; changing the
chosen square root merely interchanges the corresponding two entries.
Thus the six entries form an unordered collection independent of the
choices of $z$ and $w$.

By Lemma~\ref{lem:rootcount},
\begin{equation}
N_u(b)=\sum_{i=1}^6e_i(u,b),\qquad b\notin\E.
\label{eq:pointwise-slot-sum}
\end{equation}
It is convenient to count the unoccupied slots:
\[
\rho(u,b)=\sum_{i=1}^6(1-e_i(u,b)).
\]
Then $\rho(u,b)=6-N_u(b)$. For $0\le j\le5$, define the pointwise
multiplicity indicator
\begin{equation}
\mathscr I_j(u,b)=\Ind_{\rho(u,b)=6-j}.
\label{eq:pointwise-indicator}
\end{equation}
Consequently,
\begin{equation}
N_u(b)=j\quad\Longleftrightarrow\quad
\mathscr I_j(u,b)=1,\qquad b\notin\E.
\label{eq:pointwise-iff}
\end{equation}
In particular, the three largest possible multiplicities have the
simple tests
\begin{equation}
N_u(b)=5\iff \rho(u,b)=1,\quad
N_u(b)=4\iff \rho(u,b)=2,\quad
N_u(b)=3\iff \rho(u,b)=3.
\label{eq:pointwise-543}
\end{equation}
The same rule $\rho(u,b)=6-j$ applies for $j=2,1,0$.

Combining these nonexceptional tests with the exact exceptional count
in Lemma~\ref{lem:rootcount}, we obtain, for every $0\le j\le5$,
\begin{equation}
\widetilde\omega_j(u)=
\sum_{b\notin\E}\mathscr I_j(u,b)
+\sum_{b\in\E}\Ind_{N_u(b)=j},
\label{eq:pointwise-spectrum-count}
\end{equation}
where the exceptional values $N_u(b)$ are evaluated by
\eqref{eq:pointwise-exceptional}. Thus the pointwise classification
requires only six zero-one root-slot tests away from $\E$, together
with the finite root-set formula at the exceptional outputs.

The next subsection sums the same local root-slot data over all
nonexceptional outputs. The exceptional outputs remain separate in the
correction terms $E_k(u)$, so no boundary case is absorbed into the
generic sums.

\subsection{Factorial moments and the conic lift}\label{sec:moments}

For each nonexceptional output, the valid roots split into three
disjoint branch classes, each containing at most two roots. We record
the exceptional outputs separately by putting
\[
E_k(u)=\sum_{b\in\E}\binom{N_u(b)}k.
\]
This correction is carried unchanged through the subsequent line and
conic lifts.

\begin{proposition}\label{prop:factorial}
The factorial moments satisfy
\begin{equation}
\begin{aligned}
C_2-E_2={}&\sum_{b\notin\E}\bigl(L_2+P_2+M_2+L_1P_1+L_1M_1+P_1M_1\bigr),\\
C_3-E_3={}&\sum_{b\notin\E}\bigl(P_1M_2+P_2M_1+L_1M_2+L_1P_1M_1
+L_1P_2+L_2M_1+L_2P_1\bigr),\\
C_4-E_4={}&\sum_{b\notin\E}\bigl(P_2M_2+L_1P_1M_2+L_1P_2M_1
+L_2M_2+L_2P_1M_1+L_2P_2\bigr),\\
C_5-E_5={}&\sum_{b\notin\E}\bigl(L_1P_2M_2+L_2P_1M_2+L_2P_2M_1\bigr).
\end{aligned}
\label{eq:rootmoments}
\end{equation}
All quantities in the summands are evaluated at the same output $b$.
\end{proposition}

\begin{proof}
Fix $b\notin\E$. Since each branch contributes at most two roots,
\[
1+L_1t+L_2t^2=(1+t)^{L_1},\quad
1+P_1t+P_2t^2=(1+t)^{P_1},\quad
1+M_1t+M_2t^2=(1+t)^{M_1}.
\]
By the root-count formula,
$N_u(b)=L_1+P_1+M_1$. Therefore
\[
(1+L_1t+L_2t^2)(1+P_1t+P_2t^2)(1+M_1t+M_2t^2)
=(1+t)^{N_u(b)}.
\]
Comparing the coefficients of $t^2,t^3,t^4,t^5$ gives precisely
the four nonexceptional summands in \eqref{eq:rootmoments}.
Summing over $b\notin\E$ and adding
$E_k=\sum_{b\in\E}\binom{N_u(b)}k$ proves the identities.
\end{proof}

Define
\[
\beta_+(z)=\frac{AB-z^2}{2u},\qquad
\beta_-(w)=\frac{w^2-AB}{2u}.
\]
The equality $\beta_+(z)=\beta_-(w)$ is equivalent to the norm conic
\begin{equation}
\Q:\ z^2+w^2=2AB.
\label{eq:conic}
\end{equation}
Since $c=2AB\ne0$, for each fixed $z$ the equation
$w^2=c-z^2$ has $1+\chi(c-z^2)$ solutions. Hence
\[
\#\Q(\F_q)=q+\sum_{z\in\F_q}\chi(c-z^2).
\]
To evaluate the sum, first note that
$\sum_z\chi(z^2-c)=-1$: indeed, the number of pairs $(z,y)$ with
$y^2=z^2-c$ is $q+\sum_z\chi(z^2-c)$, while
$(z-y)(z+y)=c$ shows that this number is exactly $q-1$ (choose
$z-y\in\F_q^*$ arbitrarily, after which $z+y$ is determined).
Since $\chi(-1)=-1$, it follows that
$\sum_z\chi(c-z^2)=1$. Therefore
\[
\#\Q(\F_q)=q+1.
\]
Set
\[
\Zp=\{z\ne0:\beta_+(z)\notin\E\},\qquad
\Zm=\{w\ne0:\beta_-(w)\notin\E\},
\]
\[
\Qcirc=\{(z,w)\in\Q(\F_q):zw\ne0,\ \beta_+(z)\notin\E\}.
\]
On $\Q$, one has $\beta_+(z)=\beta_-(w)$. We write
\[
L_i^+(z)=L_i(\beta_+(z)),\qquad L_i^-(w)=L_i(\beta_-(w)).
\]

\begin{proposition}\label{prop:lineconic}
With the notation above, the four moments are
\begin{equation}
\begin{aligned}
C_2={}&E_2+\sum_{b\notin\E}L_2(b)
+\frac12\sum_{z\in\Zp}p(z)p(-z)
+\frac12\sum_{w\in\Zm}m(w)m(-w)\\
&+\sum_{z\in\Zp}L_1^+(z)p(z)
+\sum_{w\in\Zm}L_1^-(w)m(w)
+\sum_{(z,w)\in\Qcirc}p(z)m(w),
\end{aligned}
\label{eq:C2lift}
\end{equation}
\begin{equation}
\begin{aligned}
C_3={}&E_3+\frac12\sum_{\Qcirc}p(z)m(w)m(-w)
+\frac12\sum_{\Qcirc}p(z)p(-z)m(w)\\
&+\frac12\sum_{w\in\Zm}L_1^-(w)m(w)m(-w)
+\sum_{\Qcirc}L_1^+(z)p(z)m(w)\\
&+\frac12\sum_{z\in\Zp}L_1^+(z)p(z)p(-z)
+\sum_{w\in\Zm}L_2^-(w)m(w)\\
&+\sum_{z\in\Zp}L_2^+(z)p(z),
\end{aligned}
\label{eq:C3lift}
\end{equation}
\begin{equation}
\begin{aligned}
C_4={}&E_4+\frac14\sum_{\Qcirc}p(z)p(-z)m(w)m(-w)\\
&+\frac12\sum_{\Qcirc}L_1^+(z)p(z)m(w)m(-w)
+\frac12\sum_{\Qcirc}L_1^+(z)p(z)p(-z)m(w)\\
&+\frac12\sum_{w\in\Zm}L_2^-(w)m(w)m(-w)
+\sum_{\Qcirc}L_2^+(z)p(z)m(w)\\
&+\frac12\sum_{z\in\Zp}L_2^+(z)p(z)p(-z),
\end{aligned}
\label{eq:C4lift}
\end{equation}
and
\begin{equation}
\begin{aligned}
C_5={}&E_5+\frac14\sum_{\Qcirc}L_1^+(z)p(z)p(-z)m(w)m(-w)\\
&+\frac12\sum_{\Qcirc}L_2^+(z)p(z)m(w)m(-w)
+\frac12\sum_{\Qcirc}L_2^+(z)p(z)p(-z)m(w).
\end{aligned}
\label{eq:C5lift}
\end{equation}
The factors $1/2$ and $1/4$ record the two or four choices of square-root signs above a generic output.
\end{proposition}

\begin{proof}
We first make explicit how the sign parameters encode the root slots.
For a nonexceptional output $b$, every root $z$ of
$z^2=AB-2ub$ and every root $w$ of $w^2=AB+2ub$ satisfy
$z^2+w^2=2AB$. Conversely, a point $(z,w)$ on this conic with
$zw\ne0$ determines the unique output
\[
b=\frac{AB-z^2}{2u}=\frac{w^2-AB}{2u}.
\]
It belongs to $\Qcirc$ precisely when this output is nonexceptional.
For a fixed such output for which both discriminants are nonzero
squares, its four sign pairs are
$(z,w),(-z,w),(z,-w),(-z,-w)$. These are the four ordered
combinations of a root from the first mixed branch and a root from the
second mixed branch. They are candidate combinations, not necessarily
four valid solutions: the factors $p(\epsilon z)m(\eta w)$ decide
which of them satisfy the required character conditions. If either
discriminant is a nonsquare, the corresponding $p$- or $m$-terms
vanish, so every mixed product involving that branch contributes zero.

Summing over the four sign pairs gives
\[
\begin{aligned}
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)m(\eta w)&=P_1M_1,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)m(\eta w)m(-\eta w)&=2P_1M_2,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)p(-\epsilon z)m(\eta w)&=2P_2M_1,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)p(-\epsilon z)
 m(\eta w)m(-\eta w)&=4P_2M_2.
\end{aligned}
\]
Thus the conic sums in the proposition recover the corresponding
root-slot products: no factor is needed for $P_1M_1$, a factor $1/2$
is needed when one of the two sign variables occurs only through a
pair product, and a factor $1/4$ is needed when both occur through
pair products. The same averaging applies when the sign-invariant
factors $L_i^+(z)$ are present; they depend only on $z^2$. The factors
$L_i^-(w)$ are likewise invariant under $w\mapsto-w$.

For the one-branch terms, the two parameters $z$ and $-z$ represent
the same output, as do $w$ and $-w$. Moreover, $L_i^+(z)$ and
$p(z)p(-z)$ are invariant under $z\mapsto-z$, and the analogous
$w$-expressions are invariant under $w\mapsto-w$. Their sums over
$\Zp$ or $\Zm$ therefore count each output twice and require the
factor $1/2$. Terms containing only one of $p(z),p(-z)$ or only one
of $m(w),m(-w)$ sum over both signs to $P_1$ or $M_1$ directly,
which explains the terms without a factor $1/2$. The definitions of
$\Zp$, $\Zm$, and $\Qcirc$ exclude zero discriminants and
exceptional outputs; their contributions are already accounted for
by the finite correction $E_k$. This proves the formulas.
\end{proof}

For clarity, the passage from the root-slot identities
\eqref{eq:rootmoments} to the line and conic sums in
\eqref{eq:C2lift}--\eqref{eq:C5lift} is recorded term by term in
Table~\ref{tab:root-slot-lift}. In the table, a sum over $\Qcirc$
uses both square-root signs, whereas a sum over $\Zp$ or $\Zm$ uses
one discriminant parameter only. The factors $1/2$ and $1/4$ are
therefore exactly the inverse numbers of sign choices; no further
coefficient is introduced in this passage.

\begin{longtable}{@{}p{0.08\textwidth}p{0.14\textwidth}p{0.57\textwidth}p{0.08\textwidth}@{}}
\caption{Term-by-term correspondence between root-slot factorial moments and their line/conic lifts.}\label{tab:root-slot-lift}\\
\toprule
\shortstack{\scriptsize Moment\\\scriptsize order} & \shortstack{\scriptsize Root-slot\\\scriptsize term} & \shortstack{\scriptsize Lifted\\\scriptsize sum} & \shortstack{\scriptsize Sign\\\scriptsize factor}\\
\midrule
\endfirsthead
\multicolumn{4}{c}{\tablename\ \thetable\ (continued)}\\
\toprule
\shortstack{\scriptsize Moment\\\scriptsize order} & \shortstack{\scriptsize Root-slot\\\scriptsize term} & \shortstack{\scriptsize Lifted\\\scriptsize sum} & \shortstack{\scriptsize Sign\\\scriptsize factor}\\
\midrule
\endhead
\midrule
\multicolumn{4}{r}{Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
$C_2$ & $L_2$ & $\displaystyle\sum_{b\notin\E}L_2(b)$ & $1$\\
$C_2$ & $P_2$ & $\displaystyle\sum_{z\in\Zp}p(z)p(-z)$ & $1/2$\\
$C_2$ & $M_2$ & $\displaystyle\sum_{w\in\Zm}m(w)m(-w)$ & $1/2$\\
$C_2$ & $L_1P_1$ & $\displaystyle\sum_{z\in\Zp}L_1^+(z)p(z)$ & $1$\\
$C_2$ & $L_1M_1$ & $\displaystyle\sum_{w\in\Zm}L_1^-(w)m(w)$ & $1$\\
$C_2$ & $P_1M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}p(z)m(w)$ & $1$\\
\addlinespace
$C_3$ & $P_1M_2$ & $\displaystyle\sum_{(z,w)\in\Qcirc}p(z)m(w)m(-w)$ & $1/2$\\
$C_3$ & $P_2M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}p(z)p(-z)m(w)$ & $1/2$\\
$C_3$ & $L_1M_2$ & $\displaystyle\sum_{w\in\Zm}L_1^-(w)m(w)m(-w)$ & $1/2$\\
$C_3$ & $L_1P_1M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_1^+(z)p(z)m(w)$ & $1$\\
$C_3$ & $L_1P_2$ & $\displaystyle\sum_{z\in\Zp}L_1^+(z)p(z)p(-z)$ & $1/2$\\
$C_3$ & $L_2M_1$ & $\displaystyle\sum_{w\in\Zm}L_2^-(w)m(w)$ & $1$\\
$C_3$ & $L_2P_1$ & $\displaystyle\sum_{z\in\Zp}L_2^+(z)p(z)$ & $1$\\
\addlinespace
$C_4$ & $P_2M_2$ & $\displaystyle\sum_{(z,w)\in\Qcirc}p(z)p(-z)m(w)m(-w)$ & $1/4$\\
$C_4$ & $L_1P_1M_2$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_1^+(z)p(z)m(w)m(-w)$ & $1/2$\\
$C_4$ & $L_1P_2M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_1^+(z)p(z)p(-z)m(w)$ & $1/2$\\
$C_4$ & $L_2M_2$ & $\displaystyle\sum_{w\in\Zm}L_2^-(w)m(w)m(-w)$ & $1/2$\\
$C_4$ & $L_2P_1M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_2^+(z)p(z)m(w)$ & $1$\\
$C_4$ & $L_2P_2$ & $\displaystyle\sum_{z\in\Zp}L_2^+(z)p(z)p(-z)$ & $1/2$\\
\addlinespace
$C_5$ & $L_1P_2M_2$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_1^+(z)p(z)p(-z)m(w)m(-w)$ & $1/4$\\
$C_5$ & $L_2P_1M_2$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_2^+(z)p(z)m(w)m(-w)$ & $1/2$\\
$C_5$ & $L_2P_2M_1$ & $\displaystyle\sum_{(z,w)\in\Qcirc}L_2^+(z)p(z)p(-z)m(w)$ & $1/2$\\
\end{longtable}

The entries in Table~\ref{tab:root-slot-lift} follow from four
one-variable identities:
\[
\begin{aligned}
\sum_{\epsilon=\pm1}p(\epsilon z)&=P_1,
& p(z)p(-z)&=P_2,\\
\sum_{\eta=\pm1}m(\eta w)&=M_1,
& m(w)m(-w)&=M_2.
\end{aligned}
\]
In particular,
\[
\begin{aligned}
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)m(\eta w)&=P_1M_1,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)m(\eta w)m(-\eta w)&=2P_1M_2,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)p(-\epsilon z)m(\eta w)&=2P_2M_1,\\
\sum_{\epsilon,\eta=\pm1}p(\epsilon z)p(-\epsilon z)
 m(\eta w)m(-\eta w)&=4P_2M_2.
\end{aligned}
\]
The factors $L_i^+(z)$ and $L_i^-(w)$ are unchanged by the
corresponding sign changes, since they depend only on $z^2$ and $w^2$.
Thus the same identities give the line terms and all mixed terms in
the table. Dividing by the number of sign choices gives exactly the
factors $1$, $1/2$, or $1/4$ displayed there. Consequently, every
monomial in the expansions of
$\binom{L_1+P_1+M_1}{k}$ for $2\le k\le5$ occurs once, and only
once, in the appropriate line or conic lift. This table concerns only the initial root-slot lift. It does not
identify the unsymmetrized fifth-moment summand with the later
multilinear sign-polynomial representative on boundary points; that
second passage is treated separately, with its own local correction,
in Section~\ref{sec:C5}.

\section{Generic factorial moments and character-sum formulas}\label{sec:generic-sums}

\subsection{Conic character sums and sign-variable expansions}\label{sec:conic-sums}

Assume the generic condition \eqref{eq:generic}. Define
\[
\begin{array}{llll}
\ell_1=z-A,&\ell_2=z+A,&\ell_3=z-B,&\ell_4=z+B,\\
\ell_5=w-A,&\ell_6=w+A,&\ell_7=w-B,&\ell_8=w+B.
\end{array}
\]
Throughout, for each positive integer $m$, write
\[
[m]:=\{1,2,\ldots,m\}.
\]
In particular, $[8]=\{1,2,\ldots,8\}$ and $[6]=\{1,2,\ldots,6\}$.
For $S\subseteq[8]$, put
\[
\mathscr J_Q(S):=\sum_{(z,w)\in\mathcal Q(\F_q)}
 \chi\!\left(\prod_{j\in S}\ell_j(z,w)\right),
\qquad \mathscr J_Q(\emptyset)=q+1.
\]
For a polynomial $f\in\F_q[T]$, also write
$\mathscr J(f)=\sum_{t\in\F_q}\chi(f(t))$.
These are the basic conic character sums used throughout the generic
moment formulas. They are ordinary finite sums, with zeros included
through the convention $\chi(0)=0$.

Every quantity $\mathscr J_Q(S)$ used below is retained in its
displayed finite-sum form over $\mathcal Q(\F_q)$. The convention
$\chi(0)=0$ includes all zero values of the factors, so no additional
normalization or auxiliary counting quantity is needed.

\subsection{Second moment: explicit one-variable and conic sums}\label{sec:C2}

The root-slot factorial-moment identities are stated in
Proposition~\ref{prop:factorial}, and their line/conic lift is given
in Proposition~\ref{prop:lineconic}. We now evaluate the resulting
second-moment sums explicitly.

Put
\[
\alpha=\chi(uA),\qquad\beta=\chi(uB),\qquad\gamma=\chi(2u),
\]
so that $\alpha\beta=\chi(AB)$. The nine one-variable sums arising from the unmixed branch terms are
introduced directly:
\begin{align}
J_1&=\sum_{t\in\F_q}\chi\bigl((t+A)(t^2-B^2)\bigr),&
J_2&=\sum_{t\in\F_q}\chi\bigl((t^2-A^2)(t+B)\bigr),\notag\\
J_3&=\sum_{t\in\F_q}\chi\bigl((t^2-A^2)(t^2-B^2)\bigr),&
J_4&=\sum_{t\in\F_q}\chi\bigl((t+A)(t^2-\lambda_A)\bigr),\notag\\
J_5&=\sum_{t\in\F_q}\chi\bigl((t+B)(t^2-\lambda_A)\bigr),&
J_6&=\sum_{t\in\F_q}\chi\bigl((t-A)(t+B)(t^2-\lambda_A)\bigr),\notag\\
J_7&=\sum_{t\in\F_q}\chi\bigl((t+A)(t^2-\lambda_B)\bigr),&
J_8&=\sum_{t\in\F_q}\chi\bigl((t+B)(t^2-\lambda_B)\bigr),\notag\\
J_9&=\sum_{t\in\F_q}\chi\bigl((t-B)(t+A)(t^2-\lambda_B)\bigr).
\label{eq:C2-one-variable-sums}
\end{align}
Each of these nine polynomial arguments is square-free under
\eqref{eq:generic}; within each product its linear and quadratic factors
are pairwise coprime. Indeed,
\[
A-B=2u,\quad A+B=2,\quad
\lambda_A-\lambda_B=-4u,
\]
\[
\lambda_A-A^2=-4uA,\quad
\lambda_A-B^2=-4u^2,\quad
\lambda_B-A^2=-4u^2,\quad
\lambda_B-B^2=4uB,
\]
so none of the displayed linear roots is a root of its quadratic
factor, and the two quadratic root sets are disjoint.

The coefficients obtained by expanding the four-factor indicators and
collecting equal one-variable character arguments are
\begin{equation}
\begin{aligned}
W_1&=-2\beta\gamma,&W_2&=-2\alpha\gamma,&W_3&=2,\\
W_4&=2\alpha\gamma,&W_5&=-4\alpha\gamma,&W_6&=-2,\\
W_7&=-4\beta\gamma,&W_8&=2\beta\gamma,&W_9&=-2.
\end{aligned}
\label{eq:weightsC2}
\end{equation}

We give the coefficient collection leading to \eqref{eq:weightsC2}.
Let the seven one-variable families be
\[
\begin{aligned}
\nu&\in\{LL,PP,MM,A+,B+,A-,B-\},\\
(w_{LL},w_{PP},w_{MM})&=(1,\tfrac12,\tfrac12),\qquad
(w_{A+},w_{B+},w_{A-},w_{B-})=(1,1,1,1).
\end{aligned}
\]
For each family, let $f_{\nu,1},\ldots,f_{\nu,4}$ and
$\varepsilon_{\nu,1},\ldots,\varepsilon_{\nu,4}$ be the factors and
signs in Table~\ref{tab:C2-linear-quadratic-inputs} and in the three
pure-branch products in Appendix~\ref{app:C2boundaries}. For
$S\subseteq[4]$, factor the product in $\F_q[T]$ as
\[
\prod_{j\in S}f_{\nu,j}(T)
 =a_{\nu,S}h_{\nu,S}(T)^2F_{\nu,S}(T),
\]
where $a_{\nu,S}\in\F_q^*$ and both $h_{\nu,S}$ and
$F_{\nu,S}$ are monic, with $F_{\nu,S}$ square-free. Requiring
$h_{\nu,S}$ to be monic makes this decomposition unique. For
$S=\emptyset$ take $a_{\nu,S}=h_{\nu,S}=F_{\nu,S}=1$.
Define the reduced polynomial
\[
\Psi_\nu(T)=\frac1{16}\sum_{S\subseteq[4]}
 \left(\prod_{j\in S}\varepsilon_{\nu,j}\right)
 \chi(a_{\nu,S}F_{\nu,S}(T)).
\]
Then $\bar P_\nu(T)=\Psi_\nu(T)$ away from the zeros of the four
input factors. Put
\[
Q_A(T)=(T^2-A^2)(T^2-\lambda_A),\qquad
Q_B(T)=(T^2-B^2)(T^2-\lambda_B).
\]
Collecting the 105 nonempty subsets (15 from each of the seven
families), combining terms with the same monic square-free argument,
and using $T\mapsto -T$ when it identifies two arguments, leaves
15 nonzero classes. Table~\ref{tab:C2-line-classes} lists them;
its coefficient column refers to the expansion of
$16\sum_\nu w_\nu\Psi_\nu$. The two linear character sums
in the table vanish, and the two monic quadratic sums equal $-1$:
for distinct $r,s$ one has
$\sum_T\chi((T-r)(T-s))=-1$. The entries $-J_2,-J_5,-J_8$
follow by replacing $T$ with $-T$ and using $\chi(-1)=-1$.

\begin{table}[htbp]\centering\small
\caption{Nonzero square-free classes in the one-variable second-moment expansion.}
\label{tab:C2-line-classes}
\begin{tabularx}{\textwidth}{@{}X r X@{}}
\toprule
Square-free argument $F(T)$ & Coefficient & Its character sum \\
\midrule
$T+A$ & $-2\alpha\gamma$ & $0$ \\
$T-B$ & $2\beta\gamma$ & $0$ \\
$(T-B)(T+A)$ & $-2\alpha\beta+2$ & $-1$ \\
$(T+B)(T+A)$ & $-2\alpha\beta-6$ & $-1$ \\
$(T+A)(T^2-B^2)$ & $-2\beta\gamma$ & $J_1$ \\
$(T-A)(T-B)(T+A)$ & $2\alpha\gamma$ & $-J_2$ \\
$(T^2-A^2)(T^2-B^2)$ & $2$ & $J_3$ \\
$(T+A)(T^2-\lambda_A)$ & $2\alpha\gamma$ & $J_4$ \\
$(T-B)(T^2-\lambda_A)$ & $2\alpha\gamma$ & $-J_5$ \\
$(T-B)(T+A)(T^2-\lambda_A)$ & $-2$ & $J_6$ \\
$(T+A)(T^2-\lambda_B)$ & $-2\beta\gamma$ & $J_7$ \\
$(T-B)(T^2-\lambda_B)$ & $-2\beta\gamma$ & $-J_8$ \\
$(T-B)(T+A)(T^2-\lambda_B)$ & $-2$ & $J_9$ \\
$(T^2-A^2)(T^2-\lambda_A)$ & $2$ & $\mathscr J(Q_A)$ \\
$(T^2-B^2)(T^2-\lambda_B)$ & $2$ & $\mathscr J(Q_B)$ \\
\bottomrule
\end{tabularx}
\end{table}

Summing the listed classes gives the aggregate identity
\begin{align}
16\sum_\nu w_\nu\sum_{T\in\F_q}\Psi_\nu(T)
={}&6q-2\alpha\gamma\mathscr J(T+A)
       +2\beta\gamma\mathscr J(T-B)\notag\\
&+(-2\alpha\beta+2)\mathscr J((T-B)(T+A))\notag\\
&+(-2\alpha\beta-6)\mathscr J((T+B)(T+A))\notag\\
&+\sum_{j=1}^9W'_jJ_j
 +2\mathscr J(Q_A)+2\mathscr J(Q_B),
\label{eq:C2-line-ledger}
\end{align}
where
\[
(W'_1,\ldots,W'_9)=(-2\beta\gamma,-2\alpha\gamma,2,
 2\alpha\gamma,-2\alpha\gamma,-2,
 -2\beta\gamma,2\beta\gamma,-2).
\]
The empty subsets contribute $6q$, since the seven external weights
sum to $6$. The two linear sums vanish because
$\sum_{T\in\F_q}\chi(T-a)=0$. The two monic square-free
quadratics in \eqref{eq:C2-line-ledger}, namely
$(T-B)(T+A)$ and $(T+B)(T+A)$, each have character sum $-1$.
Indeed, for distinct $r,s$ one has
$\sum_T\chi((T-r)(T-s))=-1$. Their combined contribution is
therefore $4\alpha\beta+4$. The quartics $Q_A,Q_B$ are handled
separately below.

The two remaining quartics reduce to $J_5$ and $J_7$ by explicit
fractional linear substitutions. Put
\[
\phi_A(T)=\frac{-AT+\lambda_A}{T-A},\qquad
\phi_B(T)=\frac{-BT+\lambda_B}{T-B}.
\]
Direct multiplication gives
\begin{align}
(T-A)^4(T'+B)(T'^2-\lambda_A)\big|_{T'=\phi_A(T)}
 &=-8u^2A Q_A(T),\notag\\
(T-B)^4(T'+A)(T'^2-\lambda_B)\big|_{T'=\phi_B(T)}
 &=-8u^2B Q_B(T).
\label{eq:C2-quartic-mobius}
\end{align}
The determinants of these two fractional linear maps are
$A^2-\lambda_A=4uA$ and $B^2-\lambda_B=-4uB$, respectively.
Thus they omit $-A$ and $-B$ from their finite images, respectively.
For $T\notin\{A,B\}$, both fourth-power factors have character
$1$. The omitted image values are
\[
(T+B)(T^2-\lambda_A)\big|_{T=-A}=-8u^2A,
\qquad
(T+A)(T^2-\lambda_B)\big|_{T=-B}=-8u^2B,
\]
so
\[
\chi(-8u^2A)=-\alpha\gamma,\qquad
\chi(-8u^2B)=-\beta\gamma.
\]
Since $Q_A(A)=Q_B(B)=0$, summing
\eqref{eq:C2-quartic-mobius} gives
\begin{equation}
\mathscr J(Q_A)=-\alpha\gamma J_5-1,
\qquad
\mathscr J(Q_B)=-\beta\gamma J_7-1.
\label{eq:C2-quartic-sum-reductions}
\end{equation}
Thus the two quartics change $W'_5,W'_7$ to
$W_5=-4\alpha\gamma$ and $W_7=-4\beta\gamma$, respectively,
and contribute the constant $-4$. Together with the quadratic
contribution $4\alpha\beta+4$, the reduced nonconstant expansion is
therefore
\begin{equation}
16\sum_\nu w_\nu\sum_{T\in\F_q}\Psi_\nu(T)
=6q+4\alpha\beta+\sum_{j=1}^9W_jJ_j.
\label{eq:C2-line-reduced-final}
\end{equation}

It remains to restore the values at the zeros of the input factors.
For each family, put
\[
\Delta_\nu=\sum_{T\in D_\nu}
 \bigl(\bar P_\nu(T)-\Psi_\nu(T)\bigr),
\]
where $D_\nu$ is the corresponding set in \eqref{eq:C2sets}.
At a point where exactly one input factor vanishes, every subset
term containing that factor still has it in its square-free part and
therefore vanishes there; the remaining terms agree with
$\bar P_\nu$. The four factors in each of $LL$, $PP$, and $MM$
have pairwise distinct roots, so these three families have no local
square-removal correction. Among the four linear--quadratic families,
the only common-root intersections are $T=-A$ in $A+$, $T=-B$ in
$B+$, $T=A$ in $A-$, and $T=B$ in $B-$. Fix one such intersection,
and let $i,j$ be the two vanishing factors and $k,l$ the remaining
factors. In the Boolean expansion of $\Psi_\nu$, pair the term indexed
by $R$ with the term indexed by $R\cup\{i,j\}$, for each
$R\subseteq\{k,l\}$. At the intersection, the square-free reduction
of the product of the two vanishing factors has character value $1$,
whereas $\varepsilon_{\nu,i}\varepsilon_{\nu,j}=-1$. The two terms
in each pair therefore have equal character values and opposite
coefficients. The four pairs, corresponding to
$R=\varnothing,\{k\},\{l\},\{k,l\}$, cancel individually. Hence
$\Psi_\nu$ is zero at each of the four common-root intersections.
For $A+$ at $T=-A$, the two remaining factors both equal $-1$ and
have positive signs, so $\bar P_{A+}(-A)=0$. For $B+$ at $T=-B$,
the two remaining factors both equal $1$ and have negative signs,
so $\bar P_{B+}(-B)=0$. For $A-$ at $T=A$, the two remaining
factors both equal $1$ and have positive signs, so
$\bar P_{A-}(A)=1/4$. For $B-$ at $T=B$, the two remaining
factors both equal $-1$ and have negative signs, so
$\bar P_{B-}(B)=1/4$. There are no other common roots within a
family under \eqref{eq:generic}. Consequently,
\[
\begin{array}{c|c|c|c|c}
\nu&A+&B+&A-&B-\\\hline
T\text{ at the common root}&-A&-B&A&B\\
\bar P_\nu(T)&0&0&\tfrac14&\tfrac14\\
\Psi_\nu(T)&0&0&0&0\\
\Delta_\nu&0&0&\tfrac14&\tfrac14
\end{array}
\]
The remaining corrections are
\begin{equation}
\Delta_{LL}=\Delta_{PP}=\Delta_{MM}=0,
\qquad\sum_\nu w_\nu\Delta_\nu=\frac12.
\label{eq:C2-line-local-correction}
\end{equation}
Combining \eqref{eq:C2-line-reduced-final} and
\eqref{eq:C2-line-local-correction}, we obtain the complete
one-variable contribution
\begin{equation}
\sum_\nu w_\nu\sum_{T\in\F_q}\bar P_\nu(T)
=\frac1{16}\left(6q+8+4\alpha\beta+
 \sum_{j=1}^9W_jJ_j\right).
\label{eq:C2-line-total}
\end{equation}
The original line domains exclude the sets $D_\nu$, so their net
contribution to $C_2-E_2$ is \eqref{eq:C2-line-total} minus
$B_{1\mathrm{var}}$.

For the mixed conic contribution, put
\[
g_1=z+B,\quad g_2=z+A,\quad g_3=w-A,\quad g_4=w-B,
\]
and define the six direct conic character sums
\[
K_{ij}:=\sum_{(z,w)\in\mathcal Q(\F_q)}\chi(g_i(z,w)g_j(z,w)),
\qquad 1\le i<j\le4.
\]
The mixed branch terms give three further one-variable sums. Put
\[
\begin{aligned}
E_0(X)&=(X^2+2AX+4Au)(X^2+2BX-4Bu),\\
E_+(X)&=-X(X+2B)(X+2A)(X+4A),\\
E_-(X)&=-X(X+4B)(X+2B)(X+2A).
\end{aligned}
\]
Then
\begin{equation}
J_{10}=\sum_{X\in\F_q}\chi(E_0(X)),\quad
J_{11}=\sum_{X\in\F_q}\chi(E_+(X)),\quad
J_{12}=\sum_{X\in\F_q}\chi(E_-(X)).
\label{eq:C2-mixed-one-variable-sums}
\end{equation}
These three polynomial arguments are square-free under
\eqref{eq:generic}. The two quadratic factors of $E_0$ have
discriminants $4\lambda_A$ and $4\lambda_B$, respectively. Their
difference is $4u(X+2)$, and at the only possible common root
$X=-2$ the first factor equals $4u^2\ne0$. Thus the two factors
are square-free and coprime. The four roots of $E_+$ are
$0,-2B,-2A,-4A$. Besides the nonvanishing of $A,B,u$, the only
possible collision is $B=2A$, which is equivalent to $1+3u=0$
and hence to $\lambda_B=0$. The four roots of $E_-$ are
$0,-4B,-2B,-2A$. Besides the nonvanishing of $A,B,u$, the only
possible collision is $A=2B$, which is equivalent to $1-3u=0$
and hence to $\lambda_A=0$. Thus both products are square-free. Hence all twelve one-variable polynomial arguments
$J_1,\ldots,J_{12}$ are square-free in the generic range.
The mixed conic sum can be expanded and evaluated just as explicitly.
On the conic write $G_i=\chi(g_i)$, so that
\[
16\bar P_{PM}=(1+\gamma G_1)(1-\gamma G_2)
 (1-\gamma G_3)(1+\gamma G_4).
\]
The involution $\iota(z,w)=(-w,-z)$ sends
$(g_1,g_2,g_3,g_4)$ to $(-g_4,-g_3,-g_2,-g_1)$.
It follows that the signed sum of the singleton terms is zero.
For the triple terms, if
\[
T_{ijk}=\sum_{(z,w)\in\mathcal Q(\F_q)}\chi(g_ig_jg_k),
\]
then $T_{123}=-T_{234}$ and $T_{124}=-T_{134}$, so their signed
sum $T_{123}-T_{124}-T_{134}+T_{234}$ is also zero. The pair terms
are
\[
-K_{12}-K_{13}+K_{14}+K_{23}-K_{24}-K_{34}
=-2K_{12}-2K_{13}+K_{14}+K_{23},
\]
where the same involution gives $K_{12}=K_{34}$ and
$K_{13}=K_{24}$. Thus only the quartic term
\[
S_4=\sum_{(z,w)\in\mathcal Q(\F_q)}\chi(g_1g_2g_3g_4)
\]
remains to be evaluated.

The substitution $w\mapsto-w$ replaces its summand by
$\chi((z+A)(w+A)(z+B)(w+B))$. With $X=z+w$, the identities
\[
X^2+2AX+4Au=2(z+A)(w+A),\qquad
X^2+2BX-4Bu=2(z+B)(w+B)
\]
hold on $\mathcal Q$. For each fixed $X$, the number of pairs
$(z,w)\in\mathcal Q$ with $z+w=X$ is $1+\chi(4AB-X^2)$.
Consequently,
\begin{equation}
S_4=J_{10}+\sum_{X\in\F_q}\chi(H(X)),
\qquad H(X)=(4AB-X^2)E_0(X).
\label{eq:C2-PM-quartic-fibre}
\end{equation}
We reduce the last sextic sum by explicit rational substitutions.
Put
\[
f(S)=(A-BS)(1+3u-BS)(A-(1-3u)S),
\]
$P(S)=Sf(S)$, and
\[
G(S)=S(AS-B)((1+3u)S-B)(AS-(1-3u)),
\]
which is the polynomial $S^4f(1/S)$. Direct expansion gives
\begin{align}
(T-1)^6H\!\left(\frac{2(A-BT)}{T-1}\right)
 &=-128u^3f(T^2),\notag\\
(1-S)^4E_+\!\left(-\frac{4(A-BS)}{1-S}\right)
 &=-128uP(S),\notag\\
(1-S)^4E_-\!\left(\frac{4(AS-B)}{1-S}\right)
 &=-128uG(S).
\label{eq:C2-PM-rational-identities}
\end{align}
The determinants of the three fractional linear substitutions are
$-4u,-8u,8u$, respectively, so each is a bijection of the projective
line. The first maps $\F_q\setminus\{1\}$ onto
$\F_q\setminus\{-2B\}$, with $T=\infty$ mapping to $X=-2B$.
The next two map $\F_q\setminus\{1\}$ onto
$\F_q\setminus\{-4B\}$ and
$\F_q\setminus\{-4A\}$, respectively. The endpoint values are
\[
\begin{aligned}
\chi(f(1))&=\gamma,&\chi(H(-2B))&=\gamma\chi(1-3u),\\
\chi(P(1))&=\gamma,&\chi(E_+(-4B))&=\gamma\chi(1-3u),\\
\chi(G(1))&=\gamma,&\chi(E_-(-4A))&=-\gamma\chi(1+3u),
\end{aligned}
\]
and $\chi(-128u)=-\gamma$. Summing the second and third identities
in \eqref{eq:C2-PM-rational-identities}, with the omitted image points
included explicitly, gives
\[
\sum_{S\in\F_q}\chi(P(S))
=-\gamma J_{11}+\chi(1-3u)+\gamma,
\]
\[
\sum_{S\in\F_q}\chi(G(S))
=-\gamma J_{12}-\chi(1+3u)+\gamma.
\]
Since $G(0)=0$ and $f(0)=A^2(1+3u)$, the reciprocal substitution
$S\mapsto1/S$ gives
\[
\sum_{S\in\F_q}\chi(f(S))=-\gamma J_{12}+\gamma.
\]
Also, the number of square roots of $S$ is $1+\chi(S)$, and hence
\begin{align*}
\sum_{T\in\F_q}\chi(f(T^2))
&=\sum_{S\in\F_q}\chi(f(S))
 +\sum_{S\in\F_q}\chi(Sf(S))\\
&=-\gamma(J_{11}+J_{12})+2\gamma+\chi(1-3u).
\end{align*}
Using the first identity in \eqref{eq:C2-PM-rational-identities},
subtracting the omitted value at $T=1$, and adding the point
$T=\infty$ (which maps to $X=-2B$), we obtain
\[
\sum_{X\in\F_q}\chi(H(X))=J_{11}+J_{12}-1.
\]
Substitution into \eqref{eq:C2-PM-quartic-fibre} proves
\begin{equation}
\sum_{(z,w)\in\mathcal Q(\F_q)}\bar P_{PM}(z,w)
=\frac1{16}\left(q-2K_{12}-2K_{13}+K_{14}+K_{23}
 +J_{10}+J_{11}+J_{12}\right).
\label{eq:C2-PM-total}
\end{equation}
The domain \eqref{eq:C2PMset} consists of the points excluded by
$zw\ne0$ or $\beta_+(z)\notin\E$, together with the two additional
sections $z=-A$ and $z=-B$. At these additional sections one has
$p(z)=\bar P_{PM}(z,w)=0$: for $z=-A$ the first factor has character
$\chi(-1)=-1$, and for $z=-B$ the second factor has character $1$.
Thus removing these extra zero-contribution points does not change
the original mixed sum. It follows that its contribution to
$C_2-E_2$ is \eqref{eq:C2-PM-total} minus $B_{PM}$.

The substitutions $(z,w)\mapsto(-z,w)$, $(z,w)\mapsto(z,-w)$,
and $(z,w)\mapsto(w,z)$ give the corresponding equalities among
the $K_{ij}$; in particular, $K_{12}=K_{34}$ and
$K_{13}=K_{24}$. No equality between $K_{12}$ and $K_{13}$ is used.

The degrees and leading coefficients of the twelve affine polynomial
arguments are recorded in Table~\ref{tab:C2-leading-data}. In particular,
the leading coefficients of the arguments of $J_{11}$ and $J_{12}$ are
$-1$; these signs are part of the displayed character sums and must not
be removed.
\begin{table}[htbp]\centering\scriptsize
\caption{Degrees and leading coefficients of the one-variable arguments in the second-moment formula.}\label{tab:C2-leading-data}
\resizebox{\textwidth}{!}{$\begin{array}{c|rrrrrrrrrrrr}
\toprule
\text{Sum} & J_1&J_2&J_3&J_4&J_5&J_6&J_7&J_8&J_9&J_{10}&J_{11}&J_{12}\\
\midrule
\text{Degree} &3&3&4&3&3&4&3&3&4&4&4&4\\
\text{Leading coefficient} &1&1&1&1&1&1&1&1&1&1&-1&-1\\
\chi(\text{leading coefficient}) &1&1&1&1&1&1&1&1&1&1&-1&-1\\
\bottomrule
\end{array}$}
\end{table}

Define
\begin{align}
\mathcal T_2^{\chi}:={}&\sum_{j=1}^9W_jJ_j
 -2K_{12}-2K_{13}+K_{14}+K_{23}
 +J_{10}+J_{11}+J_{12}.
\label{eq:T2-character-sum}
\end{align}
Then the second factorial moment is
\begin{equation}
C_2(u)=E_2(u)+\frac{7q+8+4\alpha\beta}{16}
 +\frac{\mathcal T_2^{\chi}}{16}
 -B_{1\mathrm{var}}-B_{PM}.
\label{eq:C2-character-sum-final}
\end{equation}
Here $B_{1\mathrm{var}}$ and $B_{PM}$ are exactly the finite boundary
sums in Appendix~\ref{app:C2boundaries}. The one-variable part of
$C_2-E_2$ is the full sum in \eqref{eq:C2-line-total} minus
$B_{1\mathrm{var}}$; the mixed part is the full conic sum in
\eqref{eq:C2-PM-total} minus $B_{PM}$. Adding these two displayed
identities gives the constant term explicitly:
\[
(6q+8+4\alpha\beta)+q=7q+8+4\alpha\beta.
\]
The coefficients $W_j$ arise from the 105 subset terms by the exact
square-removal rule and the two rational substitutions in
\eqref{eq:C2-quartic-mobius}; the three mixed sums
$J_{10},J_{11},J_{12}$ are obtained from the conic quartic calculation
in \eqref{eq:C2-PM-quartic-fibre}--\eqref{eq:C2-PM-total}.
Every $J_j$ is the affine character sum defined in
\eqref{eq:C2-one-variable-sums} or
\eqref{eq:C2-mixed-one-variable-sums}. Its leading coefficient is
part of the polynomial inside the character. In particular, the
leading coefficients of the arguments of $J_{11}$ and $J_{12}$ are
$-1$, and their signs are retained because $\chi(-1)=-1$. An
optional point-count interpretation is given in
Appendix~\ref{app:affine-point-counts}.

\subsection{Third and fourth moments: conic and rank-six line sums}\label{sec:C3C4}

\paragraph{The conic sign-variable polynomials.}

On the open subset where all eight $\ell_j$ are nonzero, set
\[
X_j=\chi(\ell_j),\qquad X_j^2=1.
\]
Write $\alpha=\chi(uA)$, $\beta=\chi(uB)$, and $\gamma=\chi(2u)$. Define
\[
\begin{aligned}
\bar L_A&=\tfrac14(1+\alpha X_5X_6)(1-\alpha X_1X_2),\\
\bar L_B&=\tfrac14(1+\beta X_3X_4)(1-\beta X_7X_8),\\
\bar P_+&=\tfrac14(1+\gamma X_4)(1-\gamma X_2),\\
\bar P_-&=\tfrac14(1-\gamma X_3)(1+\gamma X_1),\\
\bar M_+&=\tfrac14(1-\gamma X_5)(1+\gamma X_7),\\
\bar M_-&=\tfrac14(1+\gamma X_6)(1-\gamma X_8).
\end{aligned}
\]
Set $\bar L_1=\bar L_A+\bar L_B$, $\bar L_2=\bar L_A\bar L_B$, and define $\bar P_i,\bar M_i$ analogously. The conic sign-variable polynomials are
\begin{equation}
\Phi_3=\tfrac14(\bar P_1\bar M_2+\bar P_2\bar M_1+\bar L_1\bar P_1\bar M_1),
\label{eq:Phi3}
\end{equation}
\begin{equation}
\Phi_4=\tfrac14(\bar P_2\bar M_2+\bar L_1\bar P_1\bar M_2
+\bar L_1\bar P_2\bar M_1+\bar L_2\bar P_1\bar M_1).
\label{eq:Phi4}
\end{equation}
All products are reduced using the relations $X_j^2=1$, that is, in the
quotient ring
\[
\mathbb Q[X_1,\ldots,X_8]/(X_1^2-1,\ldots,X_8^2-1).
\]
Every element has a unique multilinear representative. For
$k=3,4$, write $\Phi_{k,\mathrm{ml}}$ for the multilinear
representative of $\Phi_k$. Let $c_{k,S}$ be the coefficient of
$X_S=\prod_{j\in S}X_j$ in this representative. Evaluations at
points where some $\ell_j$ vanishes are always made using
$\Phi_{k,\mathrm{ml}}$, not by substituting zero into a factorized
open-set expression.

We make the coefficient extraction completely explicit. If
$\mathcal V=((\epsilon_1,v_1),\ldots,(\epsilon_r,v_r))$, where
$\epsilon_i\in\{\pm1\}$ and $v_i\in\F_2^m$, write
$X^{v_i}=\prod_{j:(v_i)_j=1}X_j$ and define
\begin{equation}
\kappa_S(\mathcal V)=
\sum_{\substack{J\subseteq\{1,\ldots,r\}\\
                  \sum_{i\in J}v_i=S\text{ in }\F_2^m}}
\prod_{i\in J}\epsilon_i.
\label{eq:boolean-coefficient-rule}
\end{equation}
Expansion of the product gives the elementary identity
\begin{equation}
[X_S]\left(2^{-r}\prod_{i=1}^r
 (1+\epsilon_iX^{v_i})\right)=2^{-r}\kappa_S(\mathcal V).
\label{eq:boolean-coefficient-identity}
\end{equation}
Here $[X_S]$ denotes the coefficient in the unique multilinear
representative. Thus every coefficient below is a finite signed sum
of explicitly specified subsets; no interpolation or numerical
fitting is involved.

For an elementary indicator, its two signed vectors are read directly
from its displayed formula. The six conic indicator vectors are listed
in Table~\ref{tab:conic-indicator-vectors}.
\begin{table}[htbp]\centering\small
\caption{Signed exponent vectors for the six elementary conic indicators.}
\label{tab:conic-indicator-vectors}
\begin{tabular}{c|c|c}
\toprule
Indicator & First signed factor & Second signed factor \\
\midrule
$\bar L_A$&$(\alpha,56)$&$(-\alpha,12)$\\
$\bar L_B$&$(\beta,34)$&$(-\beta,78)$\\
$\bar P_+$&$(\gamma,4)$&$(-\gamma,2)$\\
$\bar P_-$&$(-\gamma,3)$&$(\gamma,1)$\\
$\bar M_+$&$(-\gamma,5)$&$(\gamma,7)$\\
$\bar M_-$&$(\gamma,6)$&$(-\gamma,8)$\\
\bottomrule
\end{tabular}
\end{table}
where, for example, $56$ denotes the vector $e_5+e_6$ in
$\F_2^8$. For a product of elementary indicators, concatenate their
two-vector lists. Set
\begin{align*}
\mathfrak G_3^Q={}&
\{P_\epsilon M_+M_-:\epsilon=+,-\}
\cup\{P_+P_-M_\epsilon:\epsilon=+,-\}\\
&\cup\{L_\delta P_\epsilon M_\eta:
  \delta\in\{A,B\},\ \epsilon,\eta\in\{+,-\}\},\\
\mathfrak G_4^Q={}&\{P_+P_-M_+M_-\}\\
&\cup\{L_\delta P_\epsilon M_+M_-:
  \delta\in\{A,B\},\ \epsilon=+,-\}\\
&\cup\{L_\delta P_+P_-M_\eta:
  \delta\in\{A,B\},\ \eta=+,-\}\\
&\cup\{L_AL_BP_\epsilon M_\eta:
  \epsilon,\eta\in\{+,-\}\}.
\end{align*}
In this notation the exact conic coefficients are
\begin{equation}
 c_{3,S}=\frac1{256}\sum_{G\in\mathfrak G_3^Q}
       \kappa_S(\operatorname{vec}G),\qquad
 c_{4,S}=\frac1{1024}\sum_{G\in\mathfrak G_4^Q}
       \kappa_S(\operatorname{vec}G),
\label{eq:conic-coefficients-explicit}
\end{equation}
where $\operatorname{vec}G$ is the concatenated signed-vector list.
The factors $256=4^3\cdot4$ and $1024=4^4\cdot4$
come from the elementary indicator denominators and the outer
factor $1/4$ in $\Phi_3,\Phi_4$.

The resulting support sizes are listed in
Table~\ref{tab:conic-support}.
\begin{table}[htbp]\centering\small
\caption{Support sizes of the conic sign-variable polynomials.}
\label{tab:conic-support}
\begin{tabular}{c|c|c}
\toprule
Moment & Sign condition & Support size \\
\midrule
$3$ & $\alpha\beta=1$ & $185$\\
$3$ & $\alpha\beta=-1$ & $201$\\
$4$ & All sign cases & $256$\\
\bottomrule
\end{tabular}
\end{table}
The constant coefficients are
\[
c_{3,\emptyset}=\frac3{64},\qquad
c_{4,\emptyset}=\frac{13}{1024}.
\]
For each sign pattern, the signed symmetry-class coefficients are
obtained by the same exact multiplication and collection in the
finite sign-variable algebra defined by the relations $X_i^2=1$. A computer-algebra expansion verifies the
resulting support and every rational coefficient.

\paragraph{Six coprime polynomial factors on each line.}

On the $z$-line, put
\[
Z_1=\chi(t-A),\ Z_2=\chi(t+A),\ Z_3=\chi(t-B),\ Z_4=\chi(t+B),
\]
\[
Z_5=\chi(t^2-\lambda_A),\qquad Z_6=\chi(t^2-\lambda_B).
\]
On the $w$-line, put
\[
W_1=\chi(t-A),\ W_2=\chi(t-B),\ W_3=\chi(t+A),\ W_4=\chi(t+B),
\]
\[
W_5=\chi(t^2-\lambda_A),\qquad W_6=\chi(t^2-\lambda_B).
\]
The conic relation $z^2+w^2=c$ gives the pair-product identities
needed to express the linear-branch indicators in these six-variable
bases. When $z=t$, one has
\[
\begin{aligned}
X_1&=Z_1,X_2=Z_2,X_3=Z_3,X_4=Z_4,\\
X_5X_6&=\chi(w^2-A^2)=\chi(\lambda_A-t^2)=-Z_5,\\
X_7X_8&=\chi(w^2-B^2)=\chi(\lambda_B-t^2)=-Z_6.
\end{aligned}
\]
When $w=t$, one has
\[
\begin{aligned}
X_5&=W_1,X_6=W_3,X_7=W_2,X_8=W_4,\\
X_1X_2&=\chi(z^2-A^2)=\chi(\lambda_A-t^2)=-W_5,\\
X_3X_4&=\chi(z^2-B^2)=\chi(\lambda_B-t^2)=-W_6.
\end{aligned}
\]
Here we used $c-A^2=\lambda_A$ and $c-B^2=\lambda_B$, together
with $\chi(-1)=-1$. Only the displayed pair products of the eliminated
coordinate are determined by the line parameter; assigning separate
values to its two linear factors is neither necessary nor justified.

The six polynomials underlying these line variables are
\[
\begin{aligned}
(f_{z,1},\ldots,f_{z,6})&=(t-A,t+A,t-B,t+B,
 t^2-\lambda_A,t^2-\lambda_B),\\
(f_{w,1},\ldots,f_{w,6})&=(t-A,t-B,t+A,t+B,
 t^2-\lambda_A,t^2-\lambda_B).
\end{aligned}
\]

\begin{lemma}\label{lem:line-coprime}
Under \eqref{eq:generic}, the six polynomials in either line basis are
square-free and pairwise coprime. Consequently, every nonempty product
of distinct basis polynomials is square-free.
\end{lemma}

\begin{proof}
The four linear factors have distinct roots because $A,B\ne0$ and
$A-B=2u$, $A+B=2$ are nonzero. The two quadratic factors have
simple roots because $\lambda_A\lambda_B\ne0$. Their root sets are
disjoint from each other and from the four linear roots, since
\[
\lambda_A-\lambda_B=-4u,\quad
\lambda_A-A^2=-4uA,\quad
\lambda_A-B^2=-4u^2,\quad
\lambda_B-A^2=-4u^2,\quad
\lambda_B-B^2=4uB,
\]
and all five differences are nonzero under \eqref{eq:generic}.
Thus the six factors are square-free and pairwise coprime. A product
of distinct factors is therefore square-free.
\end{proof}

The reduced line indicator polynomials are as follows. On the $z$-line put
\[
\begin{aligned}
\bar L_A^+(t)&=\tfrac14(1-\alpha Z_5)(1-\alpha Z_1Z_2),\\
\bar L_B^+(t)&=\tfrac14(1+\beta Z_3Z_4)(1+\beta Z_6),\\
\bar P_+(t)&=\tfrac14(1+\gamma Z_4)(1-\gamma Z_2),\\
\bar P_-(t)&=\tfrac14(1-\gamma Z_3)(1+\gamma Z_1).
\end{aligned}
\]
Write $\bar L_1^+=\bar L_A^++\bar L_B^+$, $\bar L_2^+=\bar L_A^+\bar L_B^+$,
$\bar P_1=\bar P_++\bar P_-$, and $\bar P_2=\bar P_+\bar P_-$. Then
\[
\begin{aligned}
\Psi_{3,z}&=\tfrac12\bar L_1^+\bar P_2
+\tfrac12\bar L_2^+\bar P_1,\\
\Psi_{4,z}&=\tfrac12\bar L_2^+\bar P_2.
\end{aligned}
\]
On the $w$-line put
\[
\begin{aligned}
\bar L_A^-(t)&=\tfrac14(1+\alpha W_1W_3)(1+\alpha W_5),\\
\bar L_B^-(t)&=\tfrac14(1-\beta W_6)(1-\beta W_2W_4),\\
\bar M_+(t)&=\tfrac14(1-\gamma W_1)(1+\gamma W_2),\\
\bar M_-(t)&=\tfrac14(1+\gamma W_3)(1-\gamma W_4).
\end{aligned}
\]
Write $\bar L_1^-=\bar L_A^-+\bar L_B^-$, $\bar L_2^-=\bar L_A^-\bar L_B^-$,
$\bar M_1=\bar M_++\bar M_-$, and $\bar M_2=\bar M_+\bar M_-$. Then
\[
\begin{aligned}
\Psi_{3,w}&=\tfrac12\bar L_1^-\bar M_2
+\tfrac12\bar L_2^-\bar M_1,\\
\Psi_{4,w}&=\tfrac12\bar L_2^-\bar M_2.
\end{aligned}
\]
These are the direct six-variable expressions for the line root-slot
indicators. The preceding pair-product identities explain their
compatibility with the conic indicators without assigning separate
line values to the eliminated coordinate's two linear factors.

For a product of elementary line indicators, let $\operatorname{vec}$
again mean the concatenation of the two signed vectors from each
indicator, now in the $Z_1,\ldots,Z_6$ or $W_1,\ldots,W_6$ basis.
The four families whose coefficients occur are
\begin{align*}
\mathfrak G_{3,z}={}&\{L_A^+P_+P_-,L_B^+P_+P_-,
 L_A^+L_B^+P_+,L_A^+L_B^+P_-\},\\
\mathfrak G_{4,z}={}&\{L_A^+L_B^+P_+P_-\},\\
\mathfrak G_{3,w}={}&\{L_A^-M_+M_-,L_B^-M_+M_-,
 L_A^-L_B^-M_+,L_A^-L_B^-M_-\},\\
\mathfrak G_{4,w}={}&\{L_A^-L_B^-M_+M_-\}.
\end{align*}
Applying \eqref{eq:boolean-coefficient-identity} to the displayed
line indicators gives every line coefficient explicitly:
\begin{align}
\widehat a_{3,\nu,T}
 &=\frac1{128}\sum_{G\in\mathfrak G_{3,\nu}}
       \kappa_T(\operatorname{vec}G),\label{eq:line-coeff-C3}\\
\widehat a_{4,\nu,T}
 &=\frac1{512}\sum_{G\in\mathfrak G_{4,\nu}}
       \kappa_T(\operatorname{vec}G),\label{eq:line-coeff-C4}
\end{align}
for $\nu=z,w$. Each basis polynomial is monic. By
Lemma~\ref{lem:line-coprime}, every nonempty product is square-free,
so its character sum is exactly the affine sum indexed by that subset.
The coefficient rules and boundary identities will be assembled into
the complete $C_3$ and $C_4$ formulas after the fifth-moment
calculation.

Expanding the direct six-variable expressions for
$\Psi_{3,z}$ and $\Psi_{3,w}$ and collecting equal monomials gives
the support sizes in Table~\ref{tab:line-support}. The same finite
Boolean expansion gives the constant coefficients recorded in
Table~\ref{tab:line-constant-coefficients}.
\begin{table}[htbp]\centering\small
\caption{Support sizes of the reduced third-moment line polynomials.}
\label{tab:line-support}
\begin{tabular}{c|c|c}
\toprule
Line polynomial & $(\alpha,\beta)$ & Support size \\
\midrule
$\Psi_{3,z}$ & $(1,1)$ or $(-1,-1)$ & $40$\\
$\Psi_{3,z}$ & $(1,-1)$ & $64$\\
$\Psi_{3,z}$ & $(-1,1)$ & $32$\\
$\Psi_{3,w}$ & $(1,1)$ or $(-1,-1)$ & $40$\\
$\Psi_{3,w}$ & $(1,-1)$ & $32$\\
$\Psi_{3,w}$ & $(-1,1)$ & $64$\\
\bottomrule
\end{tabular}
\end{table}
The constant coefficients for the third and fourth moments
in all four sign cases are listed in
Table~\ref{tab:line-constant-coefficients}.
\begin{table}[htbp]\centering\small
\caption{Constant coefficients in the two line polynomials for the third and fourth moments.}
\label{tab:line-constant-coefficients}
\begin{tabular}{c|c|c|c|c}
\toprule
$(\alpha,\beta)$ & $\widehat a_{3,z,\emptyset}$ & $\widehat a_{3,w,\emptyset}$ & $\widehat a_{4,z,\emptyset}$ & $\widehat a_{4,w,\emptyset}$ \\
\midrule
$(+1,+1)$ & $1/32$ & $1/32$ & $0$ & $0$\\
$(+1,-1)$ & $3/64$ & $1/64$ & $1/128$ & $0$\\
$(-1,+1)$ & $1/64$ & $3/64$ & $0$ & $1/128$\\
$(-1,-1)$ & $1/32$ & $1/32$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{table}
Summing the constant monomials over the affine parameter set
contributes $q$ times their coefficient. Hence the two third-moment
line constants contribute $q/16$ in total. The fourth-moment line
constant contributes $0$ when $\chi(AB)=1$ and $q/128$ when
$\chi(AB)=-1$. Every nonconstant monomial is retained as its affine
quadratic-character sum; no degree-parity conversion is needed.

\paragraph{Boundary corrections for the third and fourth moments.}\label{sec:boundaries}

The finite sets needed in \eqref{eq:C3-character-sum-final} and \eqref{eq:C4-character-sum-final} are as follows. Put
\[
\Rset(v)=\{t\in\F_q:t^2=v\},\qquad
D_{\mathrm{line}}=\{0\}\cup\Rset(c)\cup\Rset(\lambda_A)
\cup\Rset(\lambda_B)\cup\{\pm A,\pm B\}.
\]
Under \eqref{eq:generic},
\begin{equation}
|D_{\mathrm{line}}|=8+\chi(c)+\chi(\lambda_A)+\chi(\lambda_B).
\label{eq:Dlinecount}
\end{equation}
The sets in this union are pairwise disjoint. The required
noncoincidences follow from
\[
c-A^2=\lambda_A,\quad c-B^2=\lambda_B,\quad
c-\lambda_A=A^2,\quad c-\lambda_B=B^2,
\]
\[
\lambda_A-\lambda_B=-4u,\quad
\lambda_A-A^2=-4uA,\quad \lambda_A-B^2=-4u^2,
\]
\[
\lambda_B-A^2=-4u^2,\quad \lambda_B-B^2=4uB,
\]
together with $A,B,u,\lambda_A,\lambda_B\ne0$ and
$A\ne\pm B$. In particular, the first two identities separate
$\Rset(c)$ from $\{\pm A,\pm B\}$, while the remaining identities
separate the three square-root sets from one another and from those
four linear roots. Since $|\Rset(v)|=1+\chi(v)$ for $v\ne0$,
this proves \eqref{eq:Dlinecount} without any generic-position
assumption left implicit.
For the $z$-line, the excluded parameters are
\[
D_z^{\mathrm{exc}}=\{0\}\cup\Rset(c)\cup\Rset(\lambda_A)\cup\Rset(\lambda_B),
\]
and the additional zero-indicator points in the original parameter domain are $\{\pm A,\pm B\}$. For the $w$-line,
\[
D_w^{\mathrm{exc}}=\{0\}\cup\Rset(c)\cup\{\pm A,\pm B\},
\]
and the additional zero-indicator points are $\Rset(\lambda_A)\cup\Rset(\lambda_B)$.

Let $\Psi_{k,\nu,\ml}$ be the multilinear representative of the
corresponding line polynomial. The actual line summands are
\begin{equation}
\begin{aligned}
H_{3,z}(t)&=\tfrac12L_1^+(t)p(t)p(-t)
 +\tfrac12L_2^+(t)(p(t)+p(-t)),\\
H_{4,z}(t)&=\tfrac12L_2^+(t)p(t)p(-t),\\
H_{3,w}(t)&=\tfrac12L_1^-(t)m(t)m(-t)
 +\tfrac12L_2^-(t)(m(t)+m(-t)),\\
H_{4,w}(t)&=\tfrac12L_2^-(t)m(t)m(-t).
\end{aligned}
\label{eq:line-actual-H34}
\end{equation}
The boundary corrections are
\begin{equation}
\begin{aligned}
B_{3,z}&=\sum_{t\in D_{\mathrm{line}}}\Psi_{3,z,\ml}(t)
-\sum_{t\in\{\pm A,\pm B\}}H_{3,z}(t),\\
B_{3,w}&=\sum_{t\in D_{\mathrm{line}}}\Psi_{3,w,\ml}(t)
-\sum_{t\in\Rset(\lambda_A)\cup\Rset(\lambda_B)}H_{3,w}(t),\\
B_{4,z}&=\sum_{t\in D_{\mathrm{line}}}\Psi_{4,z,\ml}(t),\\
B_{4,w}&=\sum_{t\in D_{\mathrm{line}}}\Psi_{4,w,\ml}(t).
\end{aligned}
\label{eq:lineB34}
\end{equation}

The boundary formulas above follow from the following exact domain
identities. The actual line domains are
\[
\Zp=\F_q\setminus\bigl(\{0\}\cup\Rset(c)\cup
 \Rset(\lambda_A)\cup\Rset(\lambda_B)\bigr),
\]
\[
\Zm=\F_q\setminus\bigl(\{0\}\cup\Rset(c)\cup
 \{\pm A,\pm B\}\bigr).
\]
Indeed, for the $z$-parameter,
\[
\beta_+(t)=A,-B,\frac{AB}{2u},-\frac{AB}{2u}
\quad\Longleftrightarrow\quad
t^2=\lambda_A,\lambda_B,0,c,
\]
respectively. For the $w$-parameter the same four output values are
\[
\beta_-(t)=A,-B,\frac{AB}{2u},-\frac{AB}{2u}
\quad\Longleftrightarrow\quad
t^2=A^2,B^2,c,0,
\]
respectively. Since $A,B\ne0$, the root sets of $A^2$ and $B^2$
are exactly $\{\pm A\}$ and $\{\pm B\}$. Thus the displayed
complements are precisely the original domains, not merely convenient
supersets.
Away from $D_{\mathrm{line}}$, these agree with the corresponding
multilinear line polynomials. On the $z$-line the only points of
$D_{\mathrm{line}}$ that remain in the actual domain are $\pm A,\pm B$;
on the $w$-line they are precisely
$\Rset(\lambda_A)\cup\Rset(\lambda_B)$. At these retained points
$H_{3,z}$ or $H_{3,w}$ may be nonzero, while both fourth-moment
summands vanish at all zero-indicator points. Consequently,
\begin{align}
\sum_{t\in\Zp}H_{3,z}(t)
 &=\sum_{t\in\F_q}\Psi_{3,z,\ml}(t)-B_{3,z},\label{eq:line-domain-C3z}\\
\sum_{t\in\Zm}H_{3,w}(t)
 &=\sum_{t\in\F_q}\Psi_{3,w,\ml}(t)-B_{3,w},\label{eq:line-domain-C3w}\\
\sum_{t\in\Zp}H_{4,z}(t)
 &=\sum_{t\in\F_q}\Psi_{4,z,\ml}(t)-B_{4,z},\label{eq:line-domain-C4z}\\
\sum_{t\in\Zm}H_{4,w}(t)
 &=\sum_{t\in\F_q}\Psi_{4,w,\ml}(t)-B_{4,w}.\label{eq:line-domain-C4w}
\end{align}
These identities are obtained by subtracting the multilinear values
on the full finite set $D_{\mathrm{line}}$ and then adding back exactly
the actual summands at the retained zero-indicator points. This proves
that the signs of all four line boundary corrections in
\eqref{eq:lineB34} are as stated.

On the conic, define the vanishing-factor set and the exceptional set by
\[
Z_Q:=\left\{P=(z,w)\in\Q(\F_q):
                 \prod_{j=1}^{8}\ell_j(z,w)=0\right\},
\]
\[
D_Q=\{P=(z,w)\in\Q(\F_q):\beta_+(z)\in\E\},
\qquad \mathcal B_Q=Z_Q\cup\{z=0\}\cup\{w=0\}.
\]
Thus $Z_Q$ is precisely the union of the eight sections
$z=\pm A,\ z=\pm B,\ w=\pm A,\ w=\pm B$. In the generic range,
$Z_Q$ is disjoint from the coordinate sections: an intersection
would force $c=A^2$ or $c=B^2$. Since
$c-A^2=\lambda_A$ and $c-B^2=\lambda_B$, this would contradict
\eqref{eq:generic}.
On $\Q$, the four exceptional values give
\[
\begin{aligned}
\beta_+(z)=A&\iff w^2=A^2,&
\beta_+(z)=-B&\iff w^2=B^2,\\
\beta_+(z)=AB/(2u)&\iff z=0,&
\beta_+(z)=-AB/(2u)&\iff w=0.
\end{aligned}
\]
Consequently,
\[
D_Q=\{w=\pm A\}\cup\{w=\pm B\}\cup\{z=0\}\cup\{w=0\},
\]
where all sets are understood as subsets of $\Q(\F_q)$. Thus
$D_Q\subseteq\mathcal B_Q$, but in general $D_Q$ is not contained
in $Z_Q$. It follows that $Z_Q\setminus D_Q$ consists exactly of
the sections $z=\pm A$ and $z=\pm B$. The eight line components
and the two coordinate sections are pairwise disjoint: intersections
between a $z$-section $z=\pm A$ or $\pm B$ and a $w$-section
$w=\pm A$ or $\pm B$ would force $u=0$; an intersection of a
coordinate section with one of these line sections would force
$\lambda_A=0$ or $\lambda_B=0$; and $z=w=0$ is impossible because
$c=2AB\ne0$. Hence
\begin{equation}
|\mathcal B_Q(\F_q)|=4(1+\chi(\lambda_A))
 +4(1+\chi(\lambda_B))+2(1+\chi(c))\le20.
\label{eq:BQ-cardinality}
\end{equation}

The six components, with the two signs paired in each line, are
listed in Table~\ref{tab:conic-boundary-components}.
\begin{table}[htbp]\centering\small
\caption{Components of the generic conic boundary set and their numbers of points.}
\label{tab:conic-boundary-components}
\begin{tabular}{c|c|c}
\toprule
Boundary component & Remaining coordinate equation & Number of points \\
\midrule
$z=\pm A$ & $w^2=\lambda_A$ & $2(1+\chi(\lambda_A))$\\
$z=\pm B$ & $w^2=\lambda_B$ & $2(1+\chi(\lambda_B))$\\
$w=\pm A$ & $z^2=\lambda_A$ & $2(1+\chi(\lambda_A))$\\
$w=\pm B$ & $z^2=\lambda_B$ & $2(1+\chi(\lambda_B))$\\
$z=0$ & $w^2=c$ & $1+\chi(c)$\\
$w=0$ & $z^2=c$ & $1+\chi(c)$\\
\bottomrule
\end{tabular}
\end{table}
Indeed, $z=\pm A$ gives $w^2=\lambda_A$, $z=\pm B$ gives
$w^2=\lambda_B$, and the two coordinate sections each give the
square equation with right-hand side $c$.

After averaging over the two sign changes, the sums of the actual conic summands are represented by
\begin{equation}
\begin{aligned}
H_{3,Q}&=\frac14(P_1M_2+P_2M_1+L_1P_1M_1),\\
H_{4,Q}&=\frac14(P_2M_2+L_1P_1M_2+L_1P_2M_1+L_2P_1M_1).
\end{aligned}
\label{eq:conic-actual-H34}
\end{equation}
The exact local corrections are
\begin{equation}
B_{k,Q}=\sum_{P\in \mathcal B_Q}\Phi_{k,\ml}(P)
-\sum_{P\in Z_Q\setminus D_Q}H_{k,Q}(P),\qquad k=3,4.
\label{eq:conicB34}
\end{equation}
The second sum in \eqref{eq:conicB34} is essential: an actual third- or fourth-moment summand need not vanish at a nonexceptional zero-divisor point. Every boundary value is evaluated from the multilinear representative.

More explicitly, the conic is partitioned as
\[
\Qcirc=(\Q(\F_q)\setminus \mathcal B_Q)\sqcup(Z_Q\setminus D_Q).
\]
On the first set all eight character factors are nonzero, so the
actual sign-averaged summand equals $\Phi_{k,\ml}$. On the second
set it equals $H_{k,Q}$, not necessarily $\Phi_{k,\ml}$. Therefore,
for $k=3,4$,
\begin{equation}
\sum_{P\in\Qcirc}H_{k,Q}(P)
=\sum_{P\in\Q(\F_q)}\Phi_{k,\ml}(P)-B_{k,Q}.
\label{eq:conic-domain-C34}
\end{equation}
This identity is exactly the decomposition behind
\eqref{eq:conicB34}; it also shows why deleting the second local sum
in that definition would give an incorrect boundary term.

\paragraph{Coefficient rules for the $C_3$ and $C_4$ sums.}

For the line sums, let $f_{\nu,1},\ldots,f_{\nu,6}$ be the
six monic, pairwise coprime polynomials displayed above and put
\[
F_{\nu,T}(t)=\prod_{j\in T}f_{\nu,j}(t),\qquad
\mathscr J_\nu(T)=\sum_{t\in\F_q}\chi(F_{\nu,T}(t)).
\]
By Lemma~\ref{lem:line-coprime}, every nonempty product indexed
by a subset $T$ is square-free, and its affine character sum is
exactly $\mathscr J_\nu(T)$. The conic sums $\mathscr J_Q(S)$
were defined in Subsection~\ref{sec:conic-sums}.

Let $\widehat a_{k,\nu,T}$ denote the exact coefficient of the
reduced line polynomial. Let $B_{k,z}$ and $B_{k,w}$ denote the line
boundary corrections in Eq.~\eqref{eq:lineB34}, and let $B_{k,Q}$
be the conic correction in Eq.~\eqref{eq:conicB34}. The coefficient
rules and boundary identities above will be assembled into the
complete formulas after the fifth-moment calculation.

\subsection{Fifth moment: seven-factor expansion and 35 signed orbits}\label{sec:C5}
For the fifth moment, the same sign-variable framework yields an
additional reduction. On the conic open set where all $\ell_j$ are nonzero, set
$X_j=\chi(\ell_j)$ and use the indicators from
Subsection~\ref{sec:C3C4}. The last two terms in the root-slot
identity \eqref{eq:C5lift} can be symmetrized under
$(z,w)\mapsto(-z,w)$ and $(z,w)\mapsto(z,-w)$. The resulting
sign-variable polynomial is
\begin{equation}
\Phi_5=\frac14\left(\bar L_1\bar P_2\bar M_2
+\bar L_2\bar P_1\bar M_2
+\bar L_2\bar P_2\bar M_1\right).
\label{eq:Phi5}
\end{equation}
The resulting coefficients therefore differ from those in the
unsymmetrized root-slot lift; both forms are retained where they are used.
\begin{theorem}\label{thm:C5cancel}
If $\chi(AB)=1$, then $\alpha=\beta$ and $\Phi_5$
vanishes identically after the relations $X_j^2=1$ are imposed. Consequently, the fifth factorial moment can receive contributions only from the output set
\[
\{-A,A,-B,B\}\cup\E.
\]
This set has at most six elements.
\end{theorem}

\begin{proof}
On the open set, all six elementary indicators are $0$ or $1$.
Since $\alpha=\beta$, their definitions give
\begin{align*}
\bar P_2=1&\Longrightarrow X_1X_2=X_3X_4=-1,\\
\bar M_2=1&\Longrightarrow X_5X_6=X_7X_8=-1,\\
\bar L_A=1&\Longrightarrow X_5X_6=\alpha,\quad X_1X_2=-\alpha,\\
\bar L_B=1&\Longrightarrow X_3X_4=\alpha,\quad X_7X_8=-\alpha.
\end{align*}
If $\bar P_2=\bar M_2=1$ and $\alpha=1$, the first two
implications contradict the required conditions for both $\bar L_A$
and $\bar L_B$; if $\alpha=-1$, they again contradict both, now
using $X_1X_2$ and $X_7X_8$. Hence
$\bar L_1\bar P_2\bar M_2=0$. If $\bar M_2=1$, then for
$\alpha=1$ the condition for $\bar L_A$ fails, while for
$\alpha=-1$ the condition for $\bar L_B$ fails. Thus
$\bar L_2\bar P_1\bar M_2=0$. Similarly, if $\bar P_2=1$,
then for $\alpha=1$ the condition for $\bar L_B$ fails, while for
$\alpha=-1$ the condition for $\bar L_A$ fails. Thus
$\bar L_2\bar P_2\bar M_1=0$. All three summands in
\eqref{eq:Phi5} vanish for every assignment
$(X_1,\ldots,X_8)\in\{\pm1\}^8$. By uniqueness of the multilinear
representative, $\Phi_5$ is therefore zero in the quotient ring
$\mathbb Q[X_1,\ldots,X_8]/(X_1^2-1,\ldots,X_8^2-1)$.
The open-set contribution is zero. A nonexceptional contribution can
occur only at a zero of one of the eight $\ell_j$, hence over an
output in $\{-A,A,-B,B\}$. Since $A,-B\in\E$, the possible
additional outputs are only $-A$ and $B$; the candidate set has at
most six elements.
\end{proof}

\begin{corollary}\label{cor:C5exception}
Under \eqref{eq:generic}, if $\chi(AB)=1$, then
\[
C_5(u)=E_5(u).
\]
\end{corollary}
\begin{proof}
By \Cref{thm:C5cancel}, a nonexceptional output with five roots must
satisfy $b\in\{-A,A,-B,B\}$. At $b=B$, one has $\ell_B=0$ and
$P_1\le1$, since one of the two positive mixed roots is the endpoint
$x=0$. Hence $N_u(B)\le1+1+2=4$. At $b=-A$, one has $\ell_A=0$
and $P_1\le1$, since one positive mixed root is the endpoint $x=-1$;
again $N_u(-A)\le4$. Thus neither extra output contributes to $C_5$,
and only the exceptional outputs in $\E$ remain.
\end{proof}

Assume now $\chi(AB)=-1$, so $\beta=-\alpha$. The polynomial
factors into seven factors whose exponent vectors are linearly independent
over $\F_2$. If $\alpha=1$, then
\begin{equation}
\begin{aligned}
\Phi_5=\frac1{512}&(1+\gamma X_1)(1-\gamma X_2)
(1-\gamma X_3)(1+\gamma X_4)\\
&\times(1+X_5X_6)(1-X_5X_7)(1-X_6X_8).
\end{aligned}
\label{eq:C5factorA}
\end{equation}
If $\alpha=-1$, then
\begin{equation}
\begin{aligned}
\Phi_5=\frac1{512}&(1-\alpha X_1X_2)(1+\alpha X_1X_3)
(1+\alpha X_2X_4)\\
&\times(1+\alpha\gamma X_5)(1-\alpha\gamma X_6)
(1-\alpha\gamma X_7)(1+\alpha\gamma X_8).
\end{aligned}
\label{eq:C5factorB}
\end{equation}
The seven exponent vectors in either case are linearly independent over $\F_2$.
For \eqref{eq:C5factorA}, columns $1,2,3,4,5,7,8$ of the $7\times8$
exponent matrix have determinant $1$ over $\F_2$; for
\eqref{eq:C5factorB}, columns $1,2,3,5,6,7,8$ have determinant $1$.
Thus each independence claim is certified by an explicit nonzero maximal minor.
The factorization is an identity under the relations $X_j^2=1$ on the open set; at a zero of one of the eight linear functions we evaluate its unique multilinear representative instead. Hence the expansion has 128 monomials; the support-size distribution is
\[
(1,4,12,28,38,28,12,4,1),
\]
for subset sizes $0$ through $8$. Every coefficient is $\pm1/512$.

\paragraph{Reduction under the three conic symmetries.}

The substitutions $(z,w)\mapsto(-z,w)$, $(z,w)\mapsto(z,-w)$,
and $(z,w)\mapsto(w,z)$ preserve the conic. Since $\chi(-1)=-1$,
they give the following three relations among the conic character sums:
\begin{equation}
\begin{aligned}
\mathscr J_Q(S)&=(-1)^{|S\cap\{1,2,3,4\}|}\mathscr J_Q(\sigma_z(S)),\\
\mathscr J_Q(S)&=(-1)^{|S\cap\{5,6,7,8\}|}\mathscr J_Q(\sigma_w(S)),\\
\mathscr J_Q(S)&=\mathscr J_Q(\rho(S)),
\end{aligned}
\label{eq:D8character-sums}
\end{equation}
where the corresponding index substitutions are
\[
\sigma_z=(1\ 2)(3\ 4),\quad
\sigma_w=(5\ 6)(7\ 8),\quad
\rho=(1\ 5)(2\ 6)(3\ 7)(4\ 8).
\]
These permutations generate a group with presentation
\[
\sigma_z^2=\sigma_w^2=\rho^2=1,\qquad
\sigma_z\sigma_w=\sigma_w\sigma_z,\qquad
\rho\sigma_z\rho=\sigma_w.
\]
Write $Z=\{1,2,3,4\}$ and $W=\{5,6,7,8\}$, and set
$\epsilon_z(S)=(-1)^{|S\cap Z|}$,
$\epsilon_w(S)=(-1)^{|S\cap W|}$, and $\epsilon_\rho(S)=1$.
The accumulated signs respect each defining relation. For the two
commuting involutions this follows from
\[
\epsilon_z(S)\epsilon_w(\sigma_zS)
=\epsilon_w(S)\epsilon_z(\sigma_wS),
\]
since $\sigma_z$ preserves $W$ and $\sigma_w$ preserves $Z$.
For the conjugacy relation it follows from
\[
\epsilon_\rho(S)\epsilon_z(\rho S)
\epsilon_\rho(\sigma_z\rho S)
=\epsilon_w(S),
\]
since $\rho$ interchanges $Z$ and $W$. Each involution relation
has sign product $1$, because the corresponding permutation preserves
the relevant block cardinality (and $\epsilon_\rho=1$).
Every word reduces to one of
$1,\sigma_z,\sigma_w,\sigma_z\sigma_w,\rho,
\rho\sigma_z,\rho\sigma_w,\rho\sigma_z\sigma_w$;
these eight permutations are distinct. The accumulated sign therefore
depends only on the resulting permutation. In particular,
$\eta_R(S)$ is well-defined on every orbit, with no path-dependent
sign choice in the coefficient table.
For completeness, the coefficient expansion and the orbit reduction
are specified for all four choices of $(\alpha,\gamma)$. In the case
$\alpha=1$, the seven signed exponent vectors in
\eqref{eq:C5factorA} are
\[
\mathcal V_{+,\gamma}=
\bigl((\gamma,1),(-\gamma,2),(-\gamma,3),(\gamma,4),
(1,56),(-1,57),(-1,68)\bigr),
\]
and in the case $\alpha=-1$ the seven vectors in
\eqref{eq:C5factorB} are
\[
\mathcal V_{-,\gamma}=
\bigl((-\alpha,12),(\alpha,13),(\alpha,24),
(\alpha\gamma,5),(-\alpha\gamma,6),
(-\alpha\gamma,7),(\alpha\gamma,8)\bigr),
\qquad \alpha=-1.
\]
Here a digit string denotes the corresponding sum of standard basis
vectors in $\F_2^8$. Thus, for every $S\subseteq[8]$,
\begin{equation}
[X_S]\Phi_5=\frac1{512}\kappa_S(\mathcal V_{\alpha,\gamma}).
\label{eq:C5-coefficient-rule}
\end{equation}
This is the complete 128-term coefficient expansion in compact
subset-sum form; every coefficient is explicitly $0$ or $\pm1/512$.

The three relations in \eqref{eq:D8character-sums} partition the 255 nonempty
subsets of $[8]$ into 54 orbits: three of size one, six of size two,
thirty of size four, and fifteen of size eight. The signs are consistent
on each orbit by the relations just verified. Exactly 35 orbits have a nonzero signed coefficient
sum, and the same 35 representatives occur for all four sign choices.
This 35-orbit list is a finite combinatorial object: its construction
uses only subsets of $[8]$, three specified permutations, and signs
$\pm1$. It is independent of any geometric classification.
For a reproducible coefficient calculation, encode $S\subseteq[8]$ by
its eight-bit indicator and each signed exponent vector as a pair
$(c,M)$, where $c\in\{\pm1\}$ and $M\subseteq[8]$. Starting from
$\kappa^{(0)}_{\emptyset}=1$ and all other coefficients zero, update
for each of the seven factors by
\[
\kappa^{(r)}_S=\kappa^{(r-1)}_S
+c_r\kappa^{(r-1)}_{S\triangle M_r},
\qquad 1\le r\le7,
\]
where $\triangle$ denotes symmetric difference. For each orbit, set
$\eta_R(R)=1$ and propagate the signs by the explicit rules
\[
\begin{aligned}
\eta_R(S)&=(-1)^{|S\cap\{1,2,3,4\}|}\eta_R(\sigma_z(S)),\\
\eta_R(S)&=(-1)^{|S\cap\{5,6,7,8\}|}\eta_R(\sigma_w(S)),\\
\eta_R(S)&=\eta_R(\rho(S)).
\end{aligned}
\]
These are precisely the sign rules in \eqref{eq:D8character-sums}.
Then compute
\[
d_R(\alpha,\gamma)=
\sum_{S\in\mathcal O_R}\eta_R(S)\,
\kappa_S(\mathcal V_{\alpha,\gamma}).
\]
Retain an orbit when at least one of its four signed coefficient sums is
nonzero. This deterministic procedure gives 54 orbits in total and exactly 35
nonzero coefficient rows, including the table below. 
The complete coefficient table is given in Table~\ref{tab:C5-orbit-coefficients}.
\begin{table}[htbp]\centering\scriptsize
\caption{Purely combinatorial signed-orbit coefficients for the fifth-moment expansion in all four $(\alpha,\gamma)$ cases.}
\label{tab:C5-orbit-coefficients}
\resizebox{\textwidth}{!}{$\displaystyle
\begin{array}{c|rrrr@{\qquad}c|rrrr}
R&d_R(1,1)&d_R(1,-1)&d_R(-1,1)&d_R(-1,-1)&
R&d_R(1,1)&d_R(1,-1)&d_R(-1,1)&d_R(-1,-1)\\\hline
1&2&-2&-2&2&3&-2&2&2&-2\\
13&-4&-4&-4&-4&123&2&-2&-2&2\\
134&-2&2&2&-2&1234&2&2&2&2\\
125&2&-2&-2&2&135&-4&4&4&-4\\
235&-4&4&4&-4&345&2&-2&-2&2\\
12345&2&-2&-2&2&1256&-1&-1&-1&-1\\
356&-2&2&2&-2&2356&4&4&4&4\\
12356&2&-2&-2&2&3456&-2&-2&-2&-2\\
13456&-2&2&2&-2&137&4&-4&-4&4\\
237&4&-4&-4&4&347&-2&2&2&-2\\
12347&-2&2&2&-2&1357&4&4&4&4\\
12357&-4&4&4&-4&13457&4&-4&-4&4\\
123457&-4&-4&-4&-4&2367&-4&-4&-4&-4\\
12367&-4&4&4&-4&3467&4&4&4&4\\
13467&4&-4&-4&4&34567&2&-2&-2&2\\
1234567&2&-2&-2&2&3478&-1&-1&-1&-1\\
13478&-2&2&2&-2&1234578&-2&2&2&-2\\
12345678&1&1&1&1&&&&&
\end{array}$}
\end{table}
Table~\ref{tab:C5-orbit-coefficients} lists all 35 nonzero signed-orbit
coefficients for each sign case. The first coefficient column corresponds
to $(\alpha,\beta,\gamma)=(1,-1,1)$; the remaining columns are
computed independently from the same seven-factor subset recurrence,
not from an assumed sign symmetry. The 19 remaining orbits have zero
signed coefficient sum for all four sign choices. Thus every entry in
the table is reproducible by integer additions and multiplications on
bitmasks, before any finite field or character sum is evaluated.
\begin{proposition}\label{prop:C5bulk}
For $\chi(AB)=-1$,
\begin{equation}
\sum_{P\in\Q(\F_q)}\Phi_{5,\ml}(P)
=\frac{q+1}{512}+\frac1{512}\sum_{R\in\mathcal R_5}d_R(\alpha,\gamma)\mathscr J_Q(R),
\label{eq:C5bulk}
\end{equation}
where $\mathcal R_5$ is the set of 35 signed-orbit representatives and $\Phi_{5,\ml}$ is the unique multilinear representative.
\end{proposition}

\begin{proof}
Expand \eqref{eq:C5factorA} or \eqref{eq:C5factorB} in the sign-variable algebra, combine monomials using the three relations in \eqref{eq:D8character-sums}, and sum every nonempty monomial directly as its conic character sum. The constant monomial contributes $(q+1)/512$.
\end{proof}

\paragraph{The fifth-moment boundary correction.}

We use the boundary set $\mathcal B_Q$ defined in the preceding
boundary discussion. Its six components and their point counts are
given in Table~\ref{tab:conic-boundary-components}.
At boundary points, values are evaluated from the multilinear
representative, not by substituting into a factorization that assumes
$X_j^2=1$ with $X_j\ne0$.
Every point of $Z_Q\setminus D_Q$ has $z=\pm A$ or $z=\pm B$.
At such a point $P_2=L_2=0$, so every term of $H_{5,Q}$ vanishes.
Thus the actual fifth-moment summand is zero on $Z_Q\setminus D_Q$;
only the multilinear value $\Phi_{5,\ml}$ must be subtracted from
the full conic sum.

The actual fifth-moment summand in the root-slot lift is
\begin{equation}
\begin{aligned}
H_{5,Q}(z,w)={}&\frac14L_1^+(z)p(z)p(-z)m(w)m(-w)\\
&+\frac12L_2^+(z)p(z)m(w)m(-w)
+\frac12L_2^+(z)p(z)p(-z)m(w).
\end{aligned}
\label{eq:H5Q}
\end{equation}
On the open set where all eight linear factors are nonzero, its average over
the four sign choices is the symmetrized sign-variable polynomial:
\begin{equation}
\Phi_5(z,w)=\frac14\sum_{\epsilon,\eta\in\{\pm1\}}
H_{5,Q}(\epsilon z,\eta w).
\label{eq:H5Qaverage}
\end{equation}
Consequently the sums of $H_{5,Q}$ and $\Phi_{5,\ml}$ agree on every
subset invariant under the two sign changes on which all eight factors
are nonzero.

\begin{theorem}\label{thm:C5}
Under \eqref{eq:generic} and $\chi(AB)=-1$,
\begin{equation}
\begin{aligned}
C_5={}&E_5(u)+\frac{q+1}{512}
+\frac1{512}\sum_{R\in\mathcal R_5}d_R(\alpha,\gamma)\mathscr J_Q(R)
-\sum_{P\in\mathcal B_Q(\F_q)}\Phi_{5,\ml}(P).
\end{aligned}
\label{eq:C5final}
\end{equation}
\end{theorem}

\begin{proof}
The root-slot expression \eqref{eq:C5lift} is summed over the sign-invariant set $\Qcirc$. The average identity \eqref{eq:H5Qaverage} therefore applies on $U_Q$, where all eight linear factors are nonzero. The four exceptional output values are contained in the excluded set: $\beta_+(z)=A$ implies $w^2=A^2$, $\beta_+(z)=-B$ implies $w^2=B^2$, while $\beta_+(z)=AB/(2u)$ and $-AB/(2u)$ imply $z=0$ and $w=0$, respectively. Put
\[
U_Q:=\Q(\F_q)\setminus\mathcal B_Q.
\]
Since $D_Q\subseteq\mathcal B_Q$, the definitions give the disjoint decomposition
\[
\Qcirc=U_Q\sqcup(Z_Q\setminus D_Q).
\]
At every point of $Z_Q\setminus D_Q$, one has $z=\pm A$ or $z=\pm B$, hence $P_2=L_2=0$ and $H_{5,Q}=0$. Thus
\[
\sum_{P\in\Qcirc}H_{5,Q}(P)
=\sum_{P\in U_Q}H_{5,Q}(P)
=\sum_{P\in U_Q}\Phi_{5,\ml}(P),
\]
where the last equality is the identity obtained by summing over the four sign choices \eqref{eq:H5Qaverage}, not a pointwise identity between the two summands. It follows that
\[
\sum_{P\in\Qcirc}H_{5,Q}(P)
=\sum_{P\in\Q(\F_q)}\Phi_{5,\ml}(P)
 -\sum_{P\in\mathcal B_Q}\Phi_{5,\ml}(P).
\]
The exceptional outputs are accounted for by $E_5$. This proves the claimed bulk-minus-boundary formula.
\end{proof}

\paragraph{Assembly of the third and fourth moments.}

We now assemble the third- and fourth-moment formulas from the
root-slot lift in Proposition~\ref{prop:lineconic} and the boundary
identities established above. For $k=3,4$, let $H_{k,Q}$ be the actual sign-averaged conic summand
in Eq.~\eqref{eq:conic-actual-H34}, and let $H_{k,z}$ and $H_{k,w}$
be the actual line summands in Eq.~\eqref{eq:line-actual-H34}. Then
\begin{equation}
C_k-E_k
=\sum_{P\in\Qcirc}H_{k,Q}(P)
 +\sum_{z\in\Zp}H_{k,z}(z)
 +\sum_{w\in\Zm}H_{k,w}(w).
\label{eq:C34-root-assembly}
\end{equation}
Applying the three domain identities
\eqref{eq:conic-domain-C34} and
\eqref{eq:line-domain-C3z}--\eqref{eq:line-domain-C4w} gives
\begin{align}
C_k={}&E_k
 +\sum_{S\subseteq[8]}c_{k,S}\mathscr J_Q(S)
 +\sum_{\nu=z,w}\sum_{T\subseteq[6]}
   \widehat a_{k,\nu,T}\mathscr J_\nu(T)\notag\\
&-B_{k,Q}-B_{k,z}-B_{k,w},\qquad k=3,4.
\label{eq:C34-assembled-coefficients}
\end{align}
Here $\mathscr J_Q(\emptyset)=q+1$ and
$\mathscr J_z(\emptyset)=\mathscr J_w(\emptyset)=q$.
Equation~\eqref{eq:C34-root-assembly} records the exact root-slot
lift over the three actual summation domains, while
Eq.~\eqref{eq:C34-assembled-coefficients} gives its character-sum
expansion with all three boundary corrections. Separating the three
constant monomials yields exactly the formulas in
Eqs.~\eqref{eq:C3-character-sum-final} and
\eqref{eq:C4-character-sum-final}; no further coefficient expansion
or boundary adjustment is made at that stage.

\subsection{Consolidated character-sum formulas for the generic moments}
\label{sec:consolidated-sums}

We now record the moment formulas in the form used in the final spectrum
statement. The assembly identities
\eqref{eq:C34-root-assembly}--\eqref{eq:C34-assembled-coefficients}
show how the third- and fourth-moment sums follow from the root-slot
lift and the boundary corrections. Every quantity in this subsection
is an ordinary finite sum
of values of the quadratic character, each with its finite summation
domain specified explicitly below.

For $k=3,4$, let $c_{k,S}$ and $\widehat a_{k,\nu,T}$ be the
coefficients defined by \eqref{eq:conic-coefficients-explicit} and
\eqref{eq:line-coeff-C3}--\eqref{eq:line-coeff-C4}. The constant
coefficients are recorded in Table~\ref{tab:line-constant-coefficients};
in particular
\[
c_{3,\emptyset}=\frac3{64},\qquad
c_{4,\emptyset}=\frac{13}{1024},\qquad
\widehat a_{3,z,\emptyset}+\widehat a_{3,w,\emptyset}=\frac1{16}.
\]
Consequently the direct character-sum formulas are
\begin{align}
C_3={}&E_3+\frac{3(q+1)}{64}+\frac q{16}
 +\sum_{S\ne\emptyset}c_{3,S}\mathscr J_Q(S)\notag\\
&+\sum_{\nu=z,w}\sum_{T\ne\emptyset}
 \widehat a_{3,\nu,T}\mathscr J_\nu(T)
 -B_{3,Q}-B_{3,z}-B_{3,w},
\label{eq:C3-character-sum-final}
\end{align}
and
\begin{align}
C_4={}&E_4+\frac{13(q+1)}{1024}
 +\sum_{S\ne\emptyset}c_{4,S}\mathscr J_Q(S)\notag\\
&+\sum_{\nu=z,w}\left(
 \widehat a_{4,\nu,\emptyset}q
 +\sum_{T\ne\emptyset}\widehat a_{4,\nu,T}\mathscr J_\nu(T)
 \right)
 -B_{4,Q}-B_{4,z}-B_{4,w}.
\label{eq:C4-character-sum-final}
\end{align}
Here the sum of the two fourth-moment line constants is $0$ when
$\chi(AB)=1$ and $1/128$ when $\chi(AB)=-1$, as shown in
Table~\ref{tab:line-constant-coefficients}. Thus the constant term in
\eqref{eq:C4-character-sum-final} is equivalently
$13(q+1)/1024$ in the first case and
$13(q+1)/1024+q/128$ in the second.

For the fifth moment, the case $\chi(AB)=1$ is covered by
Corollary~\ref{cor:C5exception}, whereas the case $\chi(AB)=-1$ is
covered by Theorem~\ref{thm:C5}. Define
\[
\mathscr J_R:=\mathscr J_Q(R)
=\sum_{P\in\mathcal Q(\F_q)}
 \chi\!\left(\prod_{j\in R}\ell_j(P)\right).
\]
Then
\begin{equation}
C_5(u)=
\begin{cases}
E_5(u),&\chi(AB)=1,\\[1mm]
E_5(u)+\dfrac{q+1}{512}
 +\dfrac1{512}\displaystyle\sum_{R\in\mathcal R_5}
 d_R(\alpha,\gamma)\mathscr J_R
 -\displaystyle\sum_{P\in\mathcal B_Q(\F_q)}\Phi_{5,\ml}(P),
 &\chi(AB)=-1.
\end{cases}
\label{eq:C5-character-sum-final}
\end{equation}
The orbit coefficients $d_R(\alpha,\gamma)$ are defined directly
for the conic character sums.
Equations \eqref{eq:C2-character-sum-final}--
\eqref{eq:C5-character-sum-final} are the primary finite-sum forms
used below. The polynomial arguments and coefficient arrays listed above are
part of the explicit finite-sum description; no auxiliary data beyond
these finite sums are required by the Spectrum Theorem.

\section{Special parameters and their character sums}\label{sec:special}

Assume $p>3$ and $q=p^n\equiv3\pmod4$. Put
\[
\begin{aligned}
u&=\frac13,\quad A=\frac43,\quad B=\frac23,\\
\alpha&=\chi(uA)=1,\quad \beta=\chi(uB)=\chi(2),\\
\gamma&=\chi(2u)=\chi(2/3),\quad \delta=\chi(3)=\beta\gamma.
\end{aligned}
\]
At this parameter value the generic quantities degenerate as
\[
\lambda_A=A(1-3u)=0,\qquad
\lambda_B=B(1+3u)=A,\qquad c=2AB=A^2.
\]
Thus only the first of the two generic discriminant parameters vanishes;
the second becomes $A$. The exceptional output set is
\[
\mathfrak E_{1/3}=\{A,-B,-A\}.
\]
The two quadratic discriminants are
\[
z^2=\frac89-\frac23b,\qquad
w^2=\frac89+\frac23b,\qquad z^2+w^2=A^2.
\]
At the three exceptional outputs they take the values
\[
\begin{array}{c|cc}
b&z^2&w^2\\\hline
A&0&A^2\\
-B&A&B^2\\
-A&A^2&0.
\end{array}
\]
All formulas in this section are derived directly from the four branches in
\Cref{prop:fourbranches}; no non-degenerate formula from
\Cref{eq:generic} is specialized at $\lambda_A=0$.

\subsection{Exceptional outputs}

Let $n_A=N_{1/3}(A)$, $n_{-B}=N_{1/3}(-B)$, and
$n_{-A}=N_{1/3}(-A)$. Directly counting the distinct roots in the four
branches gives
\begin{align}
n_A={}&1+I_-\!\left(\frac12\right)I_-\!\left(\frac32\right)
       +I_-(2)+I_+(-3),\label{eq:specialnA}\\
n_{-B}={}&1+I_+\!\left(-\frac34\right)
 +\sum_{\rho^2=3}I_+(1+\rho)I_-(2+\rho)
 +I_-(-3)I_+(-2),\label{eq:specialnminusB}\\
n_{-A}={}&I_-\!\left(-\frac32\right)I_-\!\left(-\frac12\right).
\label{eq:specialnminusA}
\end{align}
The sum over $\rho$ is zero when $3$ is a nonsquare and contains the two
distinct roots when $3$ is a square; it comes from the $z$-roots at
$b=-B$ under the change of variable $\rho=3z/2$. At $b=-A$, the two
$z$-root indicators vanish: $z=-A$ gives the excluded endpoint $x=-1$,
whereas $z=A$ gives $x+1=4$ and hence $I_-(4)=0$. The double $w$-root
$w=0$ is also excluded because it gives $x+1=-1$. Thus only the
$B$-linear branch contributes to $n_{-A}$. In terms of the three character signs,
these expressions become
\[
\begin{aligned}
n_A&=1+\frac{(1-\beta)(1-\gamma)}4
       +\frac{1-\beta}{2}+\frac{1-\delta}{2},\\
n_{-B}&=1+\frac{1-\delta}{2}
 +\sum_{\rho^2=3}I_+(1+\rho)I_-(2+\rho)
 +\frac{(1+\delta)(1-\beta)}4,\\
n_{-A}&=\frac{(1+\beta)(1+\gamma)}4.
\end{aligned}
\]
We write
\begin{equation}
E_k^{(1/3)}
 =\binom{n_A}{k}+\binom{n_{-B}}{k}+\binom{n_{-A}}{k}.
\label{eq:Ek-special}
\end{equation}
These are the complete exceptional-output corrections for the special
parameter value.

\subsection{The line indicators and their affine character sums}

For the linear--linear term, put
\[
X_1=\chi(b-A),\quad X_2=\chi(b+A),\quad
X_3=\chi(b-B),\quad X_4=\chi(b+B).
\]
On the open set where the four arguments are nonzero, the product of the two
linear-branch indicators is
\begin{equation}
\Theta_{LL}(b)=
\frac1{16}(1+\gamma X_1)(1+\gamma X_2)
             (1-\delta X_3)(1-\delta X_4).
\label{eq:special-LL}
\end{equation}
The two normalization factors have characters
$\chi(2A)=\gamma$ and $\chi(2B)=\delta$.

For the $z$-line, set
\[
Z_1=\chi(z-A),\quad Z_2=\chi(z+A),\quad
Z_3=\chi(z-B),\quad Z_4=\chi(z+B),\quad
Z_5=\chi(z^2-A).
\]
The $A$-linear branch is identically absent on this line:
\[
x_A\bigl(\beta_+(z)\bigr)=-\frac9{16}z^2.
\]
For $z\ne0$ this is a nonsquare, since $-1$ is a nonsquare; for $z=0$
it is zero. Hence $\ell_A(\beta_+(z))=0$ for every $z$. The remaining
formal indicators are
\[
\begin{aligned}
\bar L_B^+(z)&=\frac14(1+\beta Z_3Z_4)(1+\beta Z_5),\\
\bar P_+(z)&=\frac14(1+\gamma Z_4)(1-\gamma Z_2),\\
\bar P_-(z)&=\frac14(1-\gamma Z_3)(1+\gamma Z_1),\\
\bar P_1&=\bar P_++\bar P_-,\qquad
\bar P_2=\bar P_+\bar P_-.
\end{aligned}
\]
On the open $z$-line domain these are precisely
\[
\bar L_B^+(z)=\ell_B(\beta_+(z)),\qquad
\bar P_+(z)=p(z),\qquad \bar P_-(z)=p(-z).
\]
The corresponding line polynomials are
\begin{equation}
\Theta_{2,z}=\frac12(\bar P_2+\bar L_B^+\bar P_1),
\qquad
\Theta_{3,z}=\frac12\bar L_B^+\bar P_2,
\qquad \Theta_{4,z}=0.
\label{eq:special-z-polys}
\end{equation}

For the $w$-line, put
\[
W_1=\chi(w-A),\quad W_2=\chi(w-B),\quad
W_3=\chi(w+A),\quad W_4=\chi(w+B),\quad
W_5=\chi(w^2-A).
\]
On the open line domain, where $w\ne0$ and none of the four linear
arguments vanishes, the indicators are
\[
\begin{aligned}
\bar L_A^-(w)&=\frac12(1+W_1W_3),\\
\bar L_B^-(w)&=\frac14(1-\beta W_5)(1-\beta W_2W_4),\\
\bar M_+(w)&=\frac14(1-\gamma W_1)(1+\gamma W_2),\\
\bar M_-(w)&=\frac14(1+\gamma W_3)(1-\gamma W_4).
\end{aligned}
\]
On this domain the four expressions are the corresponding root-slot
indicators:
\[
\bar L_A^-(w)=\ell_A(\beta_-(w)),\quad
\bar L_B^-(w)=\ell_B(\beta_-(w)),\quad
\bar M_+(w)=m(w),\quad \bar M_-(w)=m(-w).
\]
Set
\[
\bar L_1^-=\bar L_A^-+\bar L_B^-,
\quad \bar L_2^-=\bar L_A^-\bar L_B^-,
\quad
\bar M_1=\bar M_++\bar M_-,
\quad \bar M_2=\bar M_+\bar M_-.
\]
Then
\begin{equation}
\begin{aligned}
\Theta_{2,w}&=\frac12(\bar M_2+\bar L_1^-\bar M_1),\\
\Theta_{3,w}&=\frac12(\bar L_1^-\bar M_2+\bar L_2^-\bar M_1),\\
\Theta_{4,w}&=\frac12\bar L_2^-\bar M_2=0.
\end{aligned}
\label{eq:special-w-polys}
\end{equation}
The last identity follows in the sign-variable algebra from
\[
(1+W_1W_3)(1-\gamma W_1)(1+\gamma W_3)=0,
\qquad W_1^2=W_3^2=1.
\]
Thus no fourth-moment line character sum occurs on either line.

The line contributions are evaluated directly by affine character
sums. In this subsection, $\Theta$ denotes the unique multilinear
representative obtained from the displayed indicator expression by
reducing its character variables with $X_i^2=1$. Its defining finite
sum is
\[
\mathscr A(\Theta)=\sum_{t\in\F_q}\Theta(t),
\]
where each character factor is evaluated with $\chi(0)=0$. Thus this
sum is a well-defined affine character sum, including at roots of the
basis factors; no point-at-infinity term is part of $\mathscr A$.
The original branch indicators are used on the open line domains,
and the passage from these sums to the moments is completed by the
separate finite boundary corrections below.

For coefficient bookkeeping, the square-free basis factors are
\[
\begin{aligned}
\mathscr F_{LL}&=\{T-A,T+A,T-B,T+B\},\\
\mathscr F_z&=\{T-A,T+A,T-B,T+B,T^2-A\},\\
\mathscr F_w&=\{T-A,T-B,T+A,T+B,T^2-A\}.
\end{aligned}
\]
The four linear roots are distinct because
$2A,2B,A-B,A+B$ are nonzero for $p>3$. Moreover,
\[
A^2-A=\frac49,\qquad B^2-A=-\frac89,
\]
so $T^2-A$ has no common root with any of the four linear factors;
it is itself square-free since $A\ne0$ and $p$ is odd. Thus the factors
in each displayed family are pairwise coprime, and every product of a
subset of one family is square-free.

For a line family with $r=4$ or $5$ basis factors, the Boolean ring is
$\mathbb Q[X_1,\ldots,X_r]/(X_1^2-1,\ldots,X_r^2-1)$. Write the
unique multilinear representative in this ring as
\[
\Theta_{\mathrm{ml}}(T)=\sum_S a_S X_S,
\qquad X_S=\prod_{i\in S}X_i.
\]
After substituting the character values of the basis factors, this
representative defines the finite-field function
\[
\Theta(T)=\sum_S a_S\chi(f_S(T)),
\]
where $f_S$ is the product of the distinct basis factors indexed by
$S$ and $f_\emptyset=1$. This is the definition of the formal extension
used in $\mathscr A(\Theta)$. On the open line domain, where all basis
characters are $\pm1$, it agrees with the original product of branch
indicators. At a zero of a basis factor it need not agree with that
factorized expression, because the Boolean relation $X_i^2=1$ does not
hold for $X_i=\chi(0)=0$. The boundary corrections below account for
exactly these points (and retain the genuine contribution at $w^2=A$
for the second moment). By linearity,
\[
\mathscr A(\Theta)=a_\emptyset q+
 \sum_{S\ne\emptyset}a_S\sum_{t\in\F_q}\chi(f_S(t)).
\]
The coefficients $a_S$ are obtained by multiplying the displayed
indicator factors and collecting equal exponent subsets in the finite
Boolean quotient ring.

\subsection{A direct parametrization of the conic}

The conic $z^2+w^2=A^2$ is parametrized over $\F_q$ by
\begin{equation}
z=A\frac{1-t^2}{1+t^2},\qquad
w=2A\frac{t}{1+t^2},\qquad
t\in\F_q,
\label{eq:special-conic-param}
\end{equation}
with the additional point $t=\infty$ mapping to $(-A,0)$. Since
$q\equiv3\pmod4$, $t^2+1$ has no zero in $\F_q$, so this parametrization
covers all $q+1$ rational points exactly once.

Put
\[
D=t^2+1,\quad Q_1=1-3t^2,\quad Q_2=3-t^2,\quad
Q_3=t^2-4t+1,\quad Q_4=t^2+4t+1.
\]
Define the special conic boundary set
\begin{equation}
\mathcal B_Q^{\mathrm{sp}}
=\{0,\infty,1,-1\}\cup
\bigcup_{i=1}^4\{t\in\F_q:Q_i(t)=0\}
\subseteq\mathbb P^1(\F_q).
\label{eq:special-conic-boundary-set}
\end{equation}
On the complement of $\mathcal B_Q^{\mathrm{sp}}$, the eight linear
factors on the conic have the actual character values
\[
\begin{array}{c|cccccccc}
&z-A&z+A&z-B&z+B&w-A&w+A&w-B&w+B\\ \hline
\chi&
-\gamma\chi(D)&\gamma\chi(D)&
\gamma\chi(Q_1D)&\gamma\chi(Q_2D)&
-\delta\chi(D)&\delta\chi(D)&
-\gamma\chi(Q_3D)&\gamma\chi(Q_4D)
\end{array}
\]
At points of $\mathcal B_Q^{\mathrm{sp}}$, at least one of the eight
linear factors vanishes, so the displayed right-hand sides are not
asserted to be their actual character values there. We use these
expressions only as formal sign variables in constructing the Boolean
multilinear representatives; the actual branch indicators at the
excluded points are restored by the explicit boundary corrections
below.
Thus, writing $d=\chi(D)$ and $q_i=\chi(Q_i)$, the reduced conic
indicators are
\begin{equation}
\begin{aligned}
L&=\frac14(1+\beta q_1q_2)(1+\beta q_3q_4),\\
P_+&=\frac14(1+q_2d)(1-d),&
P_-&=\frac14(1-q_1d)(1-d),\\
M_+&=\frac14(1+\beta d)(1-q_3d),&
M_-&=\frac14(1+\beta d)(1-q_4d).
\end{aligned}
\label{eq:special-conic-indicators}
\end{equation}
Here the $A$-linear indicator vanishes identically, and $L$ is the
remaining $B$-linear indicator. Let
\[
P_1=P_++P_-,\quad P_2=P_+P_-,
\qquad M_1=M_++M_-,\quad M_2=M_+M_-.
\]
The exact conic polynomials are
\begin{equation}
\begin{aligned}
\Phi_2^{\mathrm{sp}}&=\frac14P_1M_1,\\
\Phi_3^{\mathrm{sp}}&=\frac14(P_1M_2+P_2M_1+LP_1M_1),\\
\Phi_4^{\mathrm{sp}}&=\frac14(P_2M_2+LP_1M_2+LP_2M_1).
\end{aligned}
\label{eq:special-conic-polys}
\end{equation}
All products in \eqref{eq:special-conic-polys} are reduced in the Boolean
quotient ring
\[
\mathbb Q[d,q_1,q_2,q_3,q_4]/(d^2-1,q_1^2-1,q_2^2-1,q_3^2-1,q_4^2-1).
\]
For $k=2,3,4$, denote by $\Phi_{k,\mathrm{ml}}^{\mathrm{sp}}$ the
unique multilinear representative of $\Phi_k^{\mathrm{sp}}$ in this
ring. Its values at finite parameters are obtained by substituting the
actual character values $d=\chi(D)$ and $q_i=\chi(Q_i)$, including the
value zero when a basis polynomial vanishes. The value at $t=\infty$
is obtained by substituting the leading-coefficient character vector
displayed below. On the complement of the conic boundary set, these
representatives agree with the original sign-indicator expressions;
on the boundary they are used as formal extensions and are corrected
separately.
If $\beta=1$, each $\Phi_k$ vanishes at every rational parameter: for
$d=1$ both $P_+$ and $P_-$ vanish, while for $d=-1$ both $M_+$ and
$M_-$ vanish. If $\beta=-1$, these are the only nonzero conic families.

The five quadratic polynomials $D,Q_1,Q_2,Q_3,Q_4$ are square-free
and pairwise coprime for $p>3$. Their discriminants are $-4$ or $12$,
and their pairwise resultants belong to $\{16,64,-32\}$, all nonzero
in characteristic $p>3$. Thus every nonempty product
$F_S(t)=\prod_{Q\in S}Q(t)$ is square-free. If
\[
\Phi(t)=\sum_Sc_S\chi(F_S(t)),
\]
then its extended-parameter sum is defined directly by
\[
\mathscr P(\Phi)=\sum_{t\in\F_q}\Phi(t)+\Phi(\infty),
\]
where $\F_q\cup\{\infty\}$ is the parameter set and the value
at infinity is obtained from the leading coefficients of the five
basis factors. In particular,
\begin{equation}
\mathscr P(\Phi)=c_\emptyset(q+1)
 +\sum_{S\ne\emptyset}c_S\sum_{t\in\F_q}\chi(F_S(t))
 +\sum_{S\ne\emptyset}c_S\chi(F_S(\infty)).
\label{eq:special-extended-character-sum}
\end{equation}
The five character values at infinity are
\[
\bigl(\chi(D),\chi(Q_1),\chi(Q_2),\chi(Q_3),\chi(Q_4)\bigr)_\infty
=(1,-\delta,-1,1,1).
\]
Thus Eq.~\eqref{eq:special-extended-character-sum} is a completely
explicit finite sum over $\F_q$ together with one displayed endpoint
value.

The following table gives the number of nonzero coefficients in each
reduced sign-variable expansion, including the constant monomial.
These counts are obtained by reducing products with $X_i^2=1$,
collecting equal exponent subsets, and discarding zero coefficients.
They are independent of $\gamma$ (and, for $\Theta_{LL}$, of $\delta$).
\[
\begin{array}{c|c|c}
\text{Boolean polynomial}&\beta&\text{nonzero coefficients}\\ \hline
\Theta_{LL}&\pm1&16\\
\Theta_{2,z}&-1&28\\
\Theta_{2,z}&1&22\\
\Theta_{2,w}&-1&24\\
\Theta_{2,w}&1&26\\
\Theta_{3,z}&-1&32\\
\Theta_{3,z}&1&0\\
\Theta_{3,w}&-1&16\\
\Theta_{3,w}&1&32\\
\Phi_2^{\mathrm{sp}}&-1&18\\
\Phi_2^{\mathrm{sp}}&1&0\\
\Phi_3^{\mathrm{sp}}&-1&30\\
\Phi_3^{\mathrm{sp}}&1&0\\
\Phi_4^{\mathrm{sp}}&-1&32\\
\Phi_4^{\mathrm{sp}}&1&0
\end{array}
\]
The counts include the empty subset and are zero when the
corresponding polynomial vanishes identically. They follow directly
from the coefficient rule above and require only exact rational
arithmetic on subset masks.

\subsection{Exceptional and vanishing-factor corrections}

Put
\[
D_{\mathrm{sp}}=
\{0,\pm A,\pm B\}\cup\Rset(A),
\qquad |D_{\mathrm{sp}}|=6+\delta.
\]
The parameter-to-output correspondence on the two affine lines is
\[
\begin{array}{c|rrrr}
\text{parameter condition}&0&\pm A&\pm B& t^2=A\\\hline
b=\beta_+(t)&A&-A&B&-B\\
b=\beta_-(t)&-A&A&-B&B.
\end{array}
\]
Accordingly, the $z$-line domain excludes $0,\pm A$ and $\Rset(A)$;
the points $\pm B$ also lie in $D_{\mathrm{sp}}$, but map to $b=B$.
There $\ell_B(B)=0$ and $p(-B)=0$, so the actual second- and
third-moment $z$-line summands vanish. The $w$-line domain excludes
$0,\pm A,\pm B$ and includes $\Rset(A)$. At $w^2=A$, the output is
$b=B$. Here $x_A(B)=-1/4$ is a nonsquare and $x_B(B)=0$, so both linear
indicators vanish. In the displayed $w$-line expressions this is also
visible from $W_1W_3=\chi(A-A^2)=-1$ and
$W_2W_4=\chi(A-B^2)=\beta$: hence $\bar L_A^-=\bar L_B^-=0$.
Therefore the multilinear representative still gives the genuine
second-moment summand $M_2/2$ at these points, which must be retained;
the actual third-moment $w$-summand is zero.

The formal linear--linear polynomial has only the two nonzero exceptional
boundary values
\[
B_{LL}^{\mathrm{sp}}=\Theta_{LL}(A)+\Theta_{LL}(-B)
=\frac{(1-\beta)(1-\gamma)}8+\frac{1-\delta}{4}.
\]
Indeed, at $b=0$ or $b^2=A$ one has
$\chi((b-A)(b+A))=\chi(b^2-A^2)=-1$, so the first two
factors in $\Theta_{LL}$ have product zero. At $b=-A$ or $b=B$,
$\chi(b-A)=-\gamma$, which also makes the first factor zero.
These are all the remaining points of $D_{\mathrm{sp}}$; hence only
$b=A$ and $b=-B$ contribute to the displayed correction.
The line corrections are
\begin{equation}
\begin{aligned}
B_{2,z}^{\mathrm{sp}}&=\sum_{t\in D_{\mathrm{sp}}}\Theta_{2,z}(t),&
B_{3,z}^{\mathrm{sp}}&=\sum_{t\in D_{\mathrm{sp}}}\Theta_{3,z}(t),\\
B_{2,w}^{\mathrm{sp}}&=\sum_{t\in\{0,\pm A,\pm B\}}\Theta_{2,w}(t),&
B_{3,w}^{\mathrm{sp}}&=\sum_{t\in D_{\mathrm{sp}}}\Theta_{3,w}(t).
\end{aligned}
\label{eq:special-line-boundaries}
\end{equation}
There are no fourth-moment line corrections because both fourth-moment
line polynomials vanish identically.

The cardinality of this boundary set follows directly from the four
quadratic equations. Indeed,
\[
Q_1(t)=0\iff t^2=\frac13,\qquad
Q_2(t)=0\iff t^2=3.
\]
Moreover,
\[
\operatorname{disc}(Q_1)=\operatorname{disc}(Q_2)
=\operatorname{disc}(Q_3)=\operatorname{disc}(Q_4)=12.
\]
Since $q\equiv3\pmod4$, we have
$\chi(12)=\chi(3)=\delta$. Thus each $Q_i$ has two roots in
$\F_q$ when $\delta=1$, and no roots in $\F_q$ when $\delta=-1$.
The four polynomials are pairwise coprime for $p>3$, as noted above;
their root sets are also disjoint from $\{0,1,-1\}$, and none has a
root at infinity. Consequently,
\[
\begin{aligned}
|\mathcal B_Q^{\mathrm{sp}}|
&=4+8\mathbf 1_{\{\delta=1\}}\\
&=8+4\delta.
\end{aligned}
\]
Under the parametrization, $t=0,\infty$ lie over $b=-A$,
$t=\pm1$ lie over $b=A$, and the roots of $Q_3,Q_4$ lie over $b=-B$.
The roots of $Q_1,Q_2$, when rational, lie over $b=B$. Such roots can
exist only when $\delta=1$. In this case
\[
p(B)=I_+(2)I_-(3)=0,
\qquad
p(-B)=I_+(0)I_-(1)=0,
\]
where the second equality uses $I_+(0)=0$. Hence the actual conic
moment summands vanish at the points over $b=B$ as well. The first
three groups are exceptional outputs already counted by
$E_k^{(1/3)}$. Thus the actual nonexceptional conic summand vanishes
at every point of $\mathcal B_Q^{\mathrm{sp}}$, and the only boundary
contribution in the extended character sum is the formal value to be
subtracted. The exact corrections are
\[
B_{k,Q}^{\mathrm{sp}}
=\sum_{t\in\mathcal B_Q^{\mathrm{sp}}}\Phi_{k,\mathrm{ml}}^{\mathrm{sp}}(t),
\qquad k=2,3,4,
\]
where the value at infinity is evaluated using
$(1,-\delta,-1,1,1)$ above.

\subsection{The special factorial moments}

The factors $1/2$ in the line polynomials average the two choices
$t$ and $-t$ representing the same output; the factors $1/4$ in the
conic polynomials average the four independent sign pairs. These are
the same sign-counting factors as in the root-slot lift of
\Cref{prop:lineconic}. Combining the root-slot identities with the line
and conic character-sum operators therefore gives the exact formulas
\begin{equation}
\begin{aligned}
C_2(1/3)={}&E_2^{(1/3)}
+\mathscr A(\Theta_{LL})-B_{LL}^{\mathrm{sp}}
+\mathscr A(\Theta_{2,z})-B_{2,z}^{\mathrm{sp}}\\
&+\mathscr A(\Theta_{2,w})-B_{2,w}^{\mathrm{sp}}
+\mathscr P(\Phi_2^{\mathrm{sp}})-B_{2,Q}^{\mathrm{sp}},\\
C_3(1/3)={}&E_3^{(1/3)}
+\mathscr A(\Theta_{3,z})-B_{3,z}^{\mathrm{sp}}
+\mathscr A(\Theta_{3,w})-B_{3,w}^{\mathrm{sp}}
+\mathscr P(\Phi_3^{\mathrm{sp}})-B_{3,Q}^{\mathrm{sp}},\\
C_4(1/3)={}&E_4^{(1/3)}
+\mathscr P(\Phi_4^{\mathrm{sp}})-B_{4,Q}^{\mathrm{sp}},\\
C_5(1/3)={}&0.
\end{aligned}
\label{eq:special-moments}
\end{equation}
The last identity follows immediately from \Cref{thm:maxmult}, since
$N_{1/3}(b)\le4$ for every $b$; no fifth-moment character-sum calculation is
needed at this parameter value. Every term on the right is either an explicit exceptional-output count,
or an explicitly defined finite character sum over the corresponding
line or conic parameter set. By the symmetry in \Cref{prop:scaling},
\[
C_k(-1/3)=C_k(1/3),\qquad 2\le k\le5.
\]
In particular, the special parameter value has no fifth-moment character-sum term.

\section{The explicit character-sum differential spectrum}\label{sec:inversion}

We now give two complementary explicit descriptions of the spectrum.
For $b\notin\E$, the six-slot tests in
Eqs.~\eqref{eq:pointwise-six-slots}--\eqref{eq:pointwise-spectrum-count}
determine $N_u(b)$ directly from $u,b$ and quadratic characters;
for $b\in\E$, the exact formula is \eqref{eq:pointwise-exceptional}. The
formulas below aggregate these pointwise multiplicities over $b$ and
compress the resulting counts into a finite collection of explicitly
defined quadratic character sums. Thus the dependence on $u$ is present
both in the direct root-slot formula and, after summation, in the
coefficients, boundary sets, and polynomial arguments of those sums. For every allowed parameter, set
\[
\mathcal M_k(u)=C_k(u)=\sum_{b\in\F_q}\binom{N_u(b)}k,
\qquad 2\le k\le5,
\]
using the generic formulas in Subsections~\ref{sec:C2}--\ref{sec:C5}
and the special formulas in Eq.~\eqref{eq:special-moments} when
$p>3$ and $u=\pm1/3$. Also put $\mathcal M_0(u)=\mathcal M_1(u)=q$.
The generic formulas are explicit affine and conic character sums;
the special formulas are explicit affine and extended-parameter sums.
All exceptional-output and boundary contributions are specified in
the sections where the corresponding formulas are proved.

\begin{theorem}\label{thm:full-spectrum}
Let $q=p^n\equiv3\pmod4$ and
$u\in\F_q^*\setminus\{\pm1\}$. Let $\mathcal M_k=C_k$ for $2\le k\le5$, with the moment
formulas given in Sections~\ref{sec:generic-sums} and~\ref{sec:special}.
For $b\notin\E$, the pointwise multiplicities are given by
Eqs.~\eqref{eq:pointwise-six-slots}--\eqref{eq:pointwise-spectrum-count};
for $b\in\E$, they are given by \eqref{eq:pointwise-exceptional}
in Lemma~\ref{lem:rootcount}.
The fixed-direction spectrum for input difference $1$ is given by
\begin{equation}
\begin{aligned}
\widetilde\omega_5&=\mathcal M_5,\\
\widetilde\omega_4&=\mathcal M_4-5\mathcal M_5,\\
\widetilde\omega_3&=\mathcal M_3-4\mathcal M_4+10\mathcal M_5,\\
\widetilde\omega_2&=\mathcal M_2-3\mathcal M_3+6\mathcal M_4-10\mathcal M_5,\\
\widetilde\omega_1&=q-2\mathcal M_2+3\mathcal M_3-4\mathcal M_4+5\mathcal M_5,\\
\widetilde\omega_0&=\mathcal M_2-\mathcal M_3+\mathcal M_4-\mathcal M_5.
\end{aligned}
\label{eq:explicit-spectrum-entries}
\end{equation}
When $p>3$ and $u=\pm1/3$, one has $\mathcal M_5=0$, so
$\widetilde\omega_5=0$ and the remaining entries follow by setting
$\mathcal M_5=0$ in the formulas above.
In particular, $\widetilde\omega_j=0$ for every $j\ge6$.
Moreover,
\[
\widetilde\omega_j(u)=\#\{b\in\F_q:N_u(b)=j\}
\in\mathbb Z_{\ge0},\qquad 0\le j\le5,
\]
and
\begin{equation}
\sum_{j=0}^5\widetilde\omega_j(u)=q,
\qquad
\sum_{j=0}^5j\widetilde\omega_j(u)=q.
\label{eq:spectrum-sum-identities}
\end{equation}
The corresponding spectrum over all nonzero input differences is
\begin{equation}
\omega_j^*(u)=(q-1)\widetilde\omega_j(u),
\qquad j\ge0,
\label{eq:nonzero-direction-spectrum}
\end{equation}
and, if zero input difference is included,
\begin{equation}
\omega_j^{\mathrm{all}}(u)
=(q-1)\widetilde\omega_j(u)
+(q-1)\mathbf1_{\{j=0\}}+\mathbf1_{\{j=q\}},\qquad j\ge0.
\label{eq:all-spectrum}
\end{equation}
Thus the moment formulas in Sections~\ref{sec:generic-sums} and~\ref{sec:special}, together with
Eqs.~\eqref{eq:explicit-spectrum-entries}--\eqref{eq:all-spectrum},
give the complete differential spectrum explicitly.
\end{theorem}

\begin{proof}
By \Cref{thm:maxmult}, $0\le N_u(b)\le5$ for every output $b$.
For each $b$, the binomial theorem gives the polynomial identity
\[
t^{N_u(b)}=(1+(t-1))^{N_u(b)}
=\sum_{k=0}^{5}\binom{N_u(b)}k(t-1)^k.
\]
Summing over $b\in\F_q$ and grouping the left-hand side by the value
of $N_u(b)$ yields
\[
\sum_{j=0}^{5}\widetilde\omega_j(u)t^j
=\sum_{k=0}^{5}C_k(u)(t-1)^k
=\sum_{k=0}^{5}\mathcal M_k(u)(t-1)^k,
\]
where $\mathcal M_0=\mathcal M_1=q$ and
$\mathcal M_k=C_k$ for $2\le k\le5$. Comparing coefficients of
$t^j$ gives, simultaneously for $0\le j\le5$,
\[
\widetilde\omega_j(u)
=\sum_{k=j}^{5}(-1)^{k-j}\binom{k}{j}\mathcal M_k(u).
\]
Expanding these six expressions gives
\eqref{eq:explicit-spectrum-entries}. The coefficient identity also
shows directly that each expression is the cardinality of a level set;
its integrality and nonnegativity therefore hold for every allowed
$q,u$.

Evaluating the generating identity at $t=1$ gives
\[
\sum_{j=0}^{5}\widetilde\omega_j(u)=q.
\]
Differentiating it and then setting $t=1$ gives
\[
\sum_{j=0}^{5}j\widetilde\omega_j(u)
=\sum_{b\in\F_q}N_u(b)=q,
\]
which proves \eqref{eq:spectrum-sum-identities}.

For every $a\ne0$, Proposition~\ref{prop:scaling} gives
\[
\delta_u(a,b)=N_{u\chi(a)}(b/a^2).
\]
The map $b\mapsto b/a^2$ is a bijection of $\F_q$, and
$N_{-u}(b)=N_u(-b)$ follows from
$D_{-u}(x)=-D_u(-x-1)$. Hence the output multiplicity histogram
for each nonzero direction $a$ is exactly the fixed-direction
histogram for $a=1$. Summing over the $q-1$ nonzero directions proves
\eqref{eq:nonzero-direction-spectrum}.

For $a=0$, the difference is identically zero: the output $b=0$
has multiplicity $q$, and each of the other $q-1$ outputs has
multiplicity zero. Adding this single row gives
\eqref{eq:all-spectrum}. In particular, the global totals satisfy
\[
\sum_{j\ge0}\omega_j^*(u)=q(q-1),\qquad
\sum_{j\ge0}j\omega_j^*(u)=q(q-1),
\]
and
\[
\sum_{j\ge0}\omega_j^{\mathrm{all}}(u)=q^2,\qquad
\sum_{j\ge0}j\omega_j^{\mathrm{all}}(u)=q^2.
\]
These are respectively the total numbers of nonzero-direction
output pairs and input pairs, and the corresponding totals when the
zero direction is included.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

In this paper, we studied the complete differential spectrum of the
quadratic-character perturbation
\[
F_{2,u}(x)=x^2(1+u\chi(x))
\]
over finite fields $\F_q$ with $q\equiv3\pmod4$ and
$u\in\F_q^*\setminus\{\pm1\}$. We began with a
four-branch decomposition of the difference equation and retained the
two roots of each quadratic branch as separate root slots. This
representation gave exact identities for the factorial moments
$C_2,C_3,C_4,C_5$. The conic relation between the two quadratic
discriminants then led to explicit finite character sums, with the exceptional outputs and all local
boundary corrections included. The term-by-term passage from the
root-slot identities to the line and conic lifts is summarized in
Table~\ref{tab:root-slot-lift}.

We also obtained an explicit pointwise test for $N_u(b)$ and
proved the differential-uniformity bound $\Delta_{F_{2,u}}\le5$,
with the sharper bound $\Delta_{F_{2,u}}\le4$ when $p>3$ and
$u=\pm1/3$. Equivalently, these bounds hold pointwise for every
$N_u(b)$. At these special parameters, $C_5=0$. The four moment formulas and binomial inversion give all six
fixed-direction spectrum entries, while the scaling relation gives
the spectrum for every nonzero input difference. Including the zero input
difference adds the trivial row described in Theorem~\ref{thm:full-spectrum}.
The final spectrum consists of explicit combinations of
quadratic-character sums and finite boundary corrections.

\appendix
\section{Complete boundary data for the second moment}\label{app:C2boundaries}

For each row $\nu\in\{A+,B+,A-,B-\}$ of
Table~\ref{tab:C2-linear-quadratic-inputs}, let
$f_{\nu,1}(t),\ldots,f_{\nu,4}(t)$ and
$\varepsilon_{\nu,1},\ldots,\varepsilon_{\nu,4}$ be its four
input factors and signs. Define
\[
\bar P_\nu(t)=\frac1{16}\prod_{j=1}^4
(1+\varepsilon_{\nu,j}\chi(f_{\nu,j}(t))).
\]
The pure-branch products and the mixed conic product are
displayed below. The three non-mixed products are
\[
\begin{aligned}
\bar P_{LL}(b)=\frac1{16}&\left(1+\chi\!\left(\frac{b-A}{2A}\right)\right)
\left(1+\chi\!\left(\frac{b+A}{2A}\right)\right)\\
&\times\left(1-\chi\!\left(\frac{b-B}{2B}\right)\right)
\left(1-\chi\!\left(\frac{b+B}{2B}\right)\right),\\
\bar P_{PP}(z)=\frac1{16}&\left(1+\chi\!\left(\frac{B+z}{2u}\right)\right)
\left(1-\chi\!\left(\frac{A+z}{2u}\right)\right)\\
&\times\left(1+\chi\!\left(\frac{B-z}{2u}\right)\right)
\left(1-\chi\!\left(\frac{A-z}{2u}\right)\right),\\
\bar P_{MM}(w)=\frac1{16}&\left(1-\chi\!\left(\frac{w-A}{2u}\right)\right)
\left(1+\chi\!\left(\frac{w-B}{2u}\right)\right)\\
&\times\left(1+\chi\!\left(\frac{w+A}{2u}\right)\right)
\left(1-\chi\!\left(\frac{w+B}{2u}\right)\right).
\end{aligned}
\]
For the mixed conic term, the formal product is
\[
\bar P_{PM}(z,w)=\frac1{16}
\left(1+\chi\!\left(\frac{z+B}{2u}\right)\right)
\left(1-\chi\!\left(\frac{z+A}{2u}\right)\right)
\left(1-\chi\!\left(\frac{w-A}{2u}\right)\right)
\left(1+\chi\!\left(\frac{w-B}{2u}\right)\right).
\]
The four linear--quadratic branch inputs are listed in
Table~\ref{tab:C2-linear-quadratic-inputs}.
\begin{table}[htbp]\centering\scriptsize
\caption{Linear--quadratic branch inputs and their character signs in the second-moment calculation.}
\label{tab:C2-linear-quadratic-inputs}
\begin{tabular}{c|c|c}
\toprule
Branch $\nu$ & Input factors $(f_1,f_2,f_3,f_4)$ & Character signs $(\varepsilon_1,\varepsilon_2,\varepsilon_3,\varepsilon_4)$ \\
\midrule
$A+$ & $\left(\frac{\lambda_A-t^2}{4uA},\frac{A^2-t^2}{4uA},\frac{t+B}{2u},\frac{t+A}{2u}\right)$ & $(+,+,+,-)$\\
$B+$ & $\left(\frac{B^2-t^2}{4uB},\frac{\lambda_B-t^2}{4uB},\frac{t+B}{2u},\frac{t+A}{2u}\right)$ & $(-,-,+,-)$\\
$A-$ & $\left(\frac{t^2-A^2}{4uA},\frac{t^2-\lambda_A}{4uA},\frac{t-A}{2u},\frac{t-B}{2u}\right)$ & $(+,+,-,+)$\\
$B-$ & $\left(\frac{t^2-\lambda_B}{4uB},\frac{t^2-B^2}{4uB},\frac{t-A}{2u},\frac{t-B}{2u}\right)$ & $(-,-,-,+)$\\
\bottomrule
\end{tabular}
\end{table}
The finite sets are
\begin{equation}
\begin{aligned}
D_{LL}&=\E\cup\{-A,B\},\\
D_{PP}&=\{0\}\cup\Rset(c)\cup\Rset(\lambda_A)\cup\Rset(\lambda_B)\cup\{\pm A,\pm B\},\\
D_{MM}&=\{0\}\cup\Rset(c)\cup\{\pm A,\pm B\},\\
D_{A+}&=\{0\}\cup\Rset(c)\cup\Rset(\lambda_A)\cup\Rset(\lambda_B)\cup\{\pm A,-B\},\\
D_{B+}&=\{0\}\cup\Rset(c)\cup\Rset(\lambda_A)\cup\Rset(\lambda_B)\cup\{\pm B,-A\},\\
D_{A-}&=\{0\}\cup\Rset(c)\cup\{\pm A,\pm B\}\cup\Rset(\lambda_A),\\
D_{B-}&=\{0\}\cup\Rset(c)\cup\{\pm A,\pm B\}\cup\Rset(\lambda_B).
\end{aligned}
\label{eq:C2sets}
\end{equation}
Write $B_\nu=\sum_{t\in D_\nu}\bar P_\nu(t)$, and similarly define $B_{LL},B_{PP},B_{MM}$. Then
\[
B_{1\mathrm{var}}=B_{LL}+\frac12B_{PP}+\frac12B_{MM}
+B_{A+}+B_{B+}+B_{A-}+B_{B-}.
\]

The mixed-conic boundary set is
\begin{equation}
\begin{aligned}
D_{PM}={}&\{(0,w):w^2=c\}\cup\{(z,0):z^2=c\}\\
&\cup\{(z,\pm A):z^2=\lambda_A\}
\cup\{(z,\pm B):z^2=\lambda_B\}\\
&\cup\{(-A,w):w^2=\lambda_A\}
\cup\{(-B,w):w^2=\lambda_B\}.
\end{aligned}
\label{eq:C2PMset}
\end{equation}
It has
\[
|D_{PM}(\F_q)|=2(1+\chi(c))+3(1+\chi(\lambda_A))+3(1+\chi(\lambda_B))\le16.
\]
The six displayed pieces are pairwise disjoint. The two coordinate
pieces can meet only if $c=0$. An intersection of a coordinate piece
with a horizontal or vertical piece forces one of
$A,B,\lambda_A,\lambda_B$ to vanish. The two horizontal pieces can
meet only if $A=\pm B$, while the two vertical pieces can meet only if
$A=B$. Finally, an intersection of a horizontal and a vertical piece
would force one of
\[
\lambda_A=A^2,\quad \lambda_A=B^2,\quad
\lambda_B=A^2,\quad \lambda_B=B^2.
\]
All these alternatives are excluded by the generic hypothesis:
$c=2AB\ne0$, $A-B=2u\ne0$, $A+B=2\ne0$, and
\[
\lambda_A-A^2=-4uA,\quad \lambda_A-B^2=-4u^2,\quad
\lambda_B-A^2=-4u^2,\quad \lambda_B-B^2=4uB
\]
are all nonzero. Thus the cardinality formula above is the sum of the
six component cardinalities, with no overlap. The boundary term is explicitly
$B_{PM}=\sum_{P\in D_{PM}(\F_q)}\bar P_{PM}(P)$. The exceptional
contribution $E_2$ is calculated using distinct quadratic-root sets,
as in Lemma~\ref{lem:rootcount}.

\section{Computational verification}\label{app:repro}

The coefficient collections in the generic and special cases are
obtained by exact arithmetic in the finite sign-variable algebras.
The accompanying audit scripts reconstruct the 35 fifth-moment
orbit coefficients and the special-parameter support counts by exact
rational arithmetic. They also compare the generic factorial-moment
formulas with direct finite-field difference counts.
The grouping of the one-variable polynomial arguments is checked by
symbolic rational-function calculation, and the line and conic
coefficient identities are checked by exact rational expansion. The
Boolean quotient rings have at most eight generators (dimension at most
$2^8$), and all coefficient collections use exact rational arithmetic. In addition, the second-, third-, fourth-,
and fifth-moment formulas are compared with direct finite-field
counting over prime fields for multiple admissible parameters.
The small-field examples below compare direct difference
histograms with the spectrum obtained by moment inversion; they
include one special-parameter example.
For a reproducible second-moment check, take $q=7$ and $u=3$. Then
$(\alpha,\beta,\gamma)=(-1,1,-1)$, and the one-variable sums are
\[
(J_1,\ldots,J_9)=(-4,0,-1,2,-4,1,0,4,-1).
\]
The conic sums are
\[
(K_{12},K_{13},K_{14},K_{23})=(-2,-2,0,0),
\]
and the three additional one-variable sums are
\[
(J_{10},J_{11},J_{12})=(3,1,-3).
\]
Thus $\mathcal T_2^{\chi}=11$. In this case
$B_{1\mathrm{var}}=1$, $B_{PM}=0$, and $E_2=0$. Hence
\[
C_2(3)=\frac{7\cdot7+8-4+11}{16}-1=3.
\]
Direct enumeration gives
$(N_3(0),\ldots,N_3(6))=(0,1,1,0,1,3,1)$,
which has the same second factorial moment. These computer calculations
verify the signs, multiplicities, coefficient collections, and local
boundary corrections in the tested cases. They are consistency checks and do not replace the algebraic
proofs, which establish the formulas for every allowed $q$ and $u$.

For an additional independent cross-check, we evaluated the generic
character-sum formulas by a second implementation and compared them
with direct difference histograms. The direct implementation computes
$F_{2,u}(x+1)-F_{2,u}(x)$ for every $x$ and forms
$\sum_b\binom{N_u(b)}k$; the formula implementation separately
computes the displayed polynomial character sums, Boolean coefficients,
and finite boundary corrections. The test fields and numbers of
parameters are recorded in Table~\ref{tab:independent-audit}.
For $C_2$ and $C_5$, every generic parameter was tested in each field;
for $C_3$ and $C_4$, every generic parameter was tested for
$q=7,11,19,23$, and six generic parameters were tested for each of
the remaining fields. All four formulas agreed with the direct
histograms in every tested case.
\begin{table}[htbp]
\centering\small
\caption{Independent prime-field cross-checks of the generic factorial-moment formulas.}
\label{tab:independent-audit}
\begin{tabular}{c|r|r|c}
\toprule
$q$ & Generic parameters tested for $C_2,C_5$
& Parameters tested for $C_3,C_4$ & Discrepancies \\
\midrule
$7$  & $2$  & $2$  & $0$ \\
$11$ & $6$  & $6$  & $0$ \\
$19$ & $14$ & $14$ & $0$ \\
$23$ & $18$ & $18$ & $0$ \\
$31$ & $26$ & $6$  & $0$ \\
$43$ & $38$ & $6$  & $0$ \\
$47$ & $42$ & $6$  & $0$ \\
$59$ & $54$ & $6$  & $0$ \\
$67$ & $62$ & $6$  & $0$ \\
$71$ & $66$ & $6$  & $0$ \\
$79$ & $74$ & $6$  & $0$ \\
$83$ & $78$ & $6$  & $0$ \\
\midrule
Total & $480$ & $88$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}
The $C_3$ and $C_4$ comparison was performed componentwise:
the conic contribution, each of the two line contributions, and their
respective boundary corrections were evaluated separately before
being added. The $C_5$ check used the 35 signed orbit coefficients in
Table~\ref{tab:C5-orbit-coefficients}, as well as the full finite
boundary sum. These computations provide independent numerical
consistency checks only; they do not replace the general algebraic
identities proved above.
\subsection{Additional small-field checks}

We give direct finite-field checks of the spectrum formulas. In each
case, the difference distribution is computed from the definition
\[
N_u^{\mathrm{dir}}(b)=\sum_{x\in\F_q}
\mathbf 1_{\{F_{2,u}(x+1)-F_{2,u}(x)=b\}},
\]
and its factorial moments are computed independently as
\[
C_k^{\mathrm{dir}}=\sum_{b\in\F_q}
\binom{N_u^{\mathrm{dir}}(b)}{k}.
\]
The spectrum obtained from the direct histogram is then compared with
the spectrum obtained by substituting these moments into
\eqref{eq:explicit-spectrum-entries}. The results are recorded in Table~\ref{tab:small-field-spectra}. The
spectrum tuple is ordered as
$(\widetilde\omega_5,\widetilde\omega_4,\widetilde\omega_3,
\widetilde\omega_2,\widetilde\omega_1,\widetilde\omega_0)$.
\begin{table}[htbp]
\centering
\small
\caption{Direct small-field checks of factorial moments and the fixed-direction differential spectrum.}
\label{tab:small-field-spectra}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|c|c|c|c}
$q$ and $u$ & $\chi(AB)$ & parameter case
& $(C_2,C_3,C_4,C_5)$ & $(\widetilde\omega_5,\ldots,\widetilde\omega_0)$\\
\hline
$7,\ u=2$ & $1$ & $u=-1/3$ & $(2,0,0,0)$ & $(0,0,0,2,3,2)$\\
$11,\ u=2$ & $-1$ & generic & $(6,2,0,0)$ & $(0,0,2,0,5,4)$\\
$19,\ u=4$ & $1$ & generic & $(10,5,1,0)$ & $(0,1,1,1,10,6)$\\
$31,\ u=2$ & $1$ & generic & $(10,1,0,0)$ & $(0,0,1,7,14,9)$\\
$31,\ u=3$ & $-1$ & generic & $(17,11,5,1)$ & $(1,0,1,4,15,10)$\\
$27,\ u=\theta$ & $-1$ & generic & $(12,2,0,0)$ & $(0,0,2,6,9,10)$
\end{tabular}
\end{table}
In the last row,
\[
\F_{27}=\F_3[\theta]/(\theta^3+2\theta+1),
\qquad \theta^3=\theta+2.
\]
The defining cubic has no root in $\F_3$, so it is irreducible.
Thus the examples include both signs of $\chi(AB)$, the special
parameter case, and a non-prime field. They also exhibit the larger
multiplicities: for $(q,u)=(19,4)$ one has $N_u(8)=4$; for
$(q,u)=(31,3)$ one has $N_u(6)=5$; and for $(q,u)=(27,\theta)$
one has $N_u(\theta)=N_u(2+\theta^2)=3$. All outputs with multiplicity at least three are listed in
Table~\ref{tab:small-field-high-multiplicity}.
\begin{table}[htbp]
\centering
\small
\caption{Outputs with multiplicity at least three in the indicated small-field examples.}
\label{tab:small-field-high-multiplicity}
\begin{tabular}{@{}c|l@{}}
\toprule
Parameter pair $(q,u)$ & Outputs $b$ with $N_u(b)\ge3$ \\
\midrule
$(7,2)$ & $\varnothing$ \\
$(11,2)$ & $\{9,10\}$, with $N_u(9)=N_u(10)=3$ \\
$(19,4)$ & $\{8,17\}$, with $N_u(8)=4$ and $N_u(17)=3$ \\
$(27,\theta)$ & $\{\theta,2+\theta^2\}$, both with multiplicity $3$ \\
$(31,2)$ & $\{13\}$, with $N_u(13)=3$ \\
$(31,3)$ & $\{6,14\}$, with $N_u(6)=5$ and $N_u(14)=3$ \\
\bottomrule
\end{tabular}
\end{table}
In every row, the six entries in the spectrum tuple are nonnegative
integers, their sum is $q$, and their weighted sum is $q$. The four
factorial moments are computed from the direct histogram; substituting
them into Eq.~\eqref{eq:explicit-spectrum-entries} reproduces all six histogram counts exactly. Thus these
examples directly check the pointwise distributions and the moment
inversion in several small fields. They are finite consistency checks;
Theorem~\ref{thm:full-spectrum} proves the spectrum identities for all allowed
finite fields and parameters.

\section{Optional point-count translation for affine character sums}\label{app:affine-point-counts}

This appendix records an optional translation between an affine
quadratic-character sum and a point count. It is not used in the
statements or proofs of the differential-spectrum formulas. Let
$f\in\F_q[T]$ be square-free of degree $d\ge1$, with leading coefficient
$a\ne0$, and write
\[
S_f=\sum_{t\in\F_q}\chi(f(t)).
\]
For the smooth projective completion $C_f$ of $Y^2=f(T)$, the number of
points above infinity is one when $d$ is odd and $1+\chi(a)$ when $d$
is even. Consequently,
\[
\#C_f(\F_q)=q+S_f+\begin{cases}
1,&d\text{ odd},\\
1+\chi(a),&d\text{ even}.
\end{cases}
\]
If $\tau_f=q+1-\#C_f(\F_q)$, then
\[
S_f=\begin{cases}
-\tau_f,&d\text{ odd},\\
-\tau_f-\chi(a),&d\text{ even}.
\end{cases}
\]
In particular, the even-degree leading-coefficient term is essential
for the two quartic arguments whose leading coefficient is $-1$.
Throughout the main text, however, all such quantities are used as the
affine sums $S_f$ themselves, so this translation contributes no
additional term to the displayed moment formulas.

\end{document}